\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,fancyhdr,microtype}
\usepackage{mathrsfs}
\definecolor{sea}{HTML}{00685F}
\usepackage[colorlinks,allcolors=sea,pdfauthor={Zhongpai Gao},pdftitle={Formal Frobenius Sections and Truncated Intersection Lengths over Number Fields}]{hyperref}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\oa}{\mathcal O}
\newcommand{\A}{\mathfrak a}
\newcommand{\B}{\mathfrak b}
\newcommand{\D}{\mathfrak d}
\newcommand{\f}{\mathfrak f}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\NN}{\mathrm N}
\newcommand{\LL}{\mathscr L}
\newcommand{\len}{\operatorname{length}}
\newcommand{\ct}{\operatorname{cont}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\first}{\operatorname{ord}_T}
\newcommand{\FF}{\mathcal F}
\newcommand{\cls}{\operatorname{Cl}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ds}{\displaystyle}

\title{\bfseries Formal Frobenius Sections and Truncated\\Intersection Lengths over Number Fields}
\author{Zhongpai Gao}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For each number field we construct a family of power series indexed by ideals. Two series agree modulo a prime ideal exactly when their labels differ by a power of that prime. We find the first coefficient that tells them apart. For interpolation at two points we prove a sharp linear error bound for the loss of Taylor data at a fixed place.

The coefficients generate a lattice. We bound the total error as a moving cutoff sets coordinates and sums of coordinates to zero. Over $\QQ(\sqrt2)$ we compute the average cost of choosing shortest lines. Comparing two cutoffs in two metrics then gives a test for the Riemann hypothesis for all positive powers of one Hecke character. The comparison measures a weighted sum of squares of prime sums.

Over an arbitrary number field, ordered pairs of labels give absolute squares for complex characters. For each fixed finite modulus a single scale suffices outside a countable exceptional set. In a two-interval model we bound the spread of the slopes and find an optimal restriction using groups of four coordinates. It reduces the mean cost while preserving the prime sum. The required cancellation among primes remains open.
\end{abstract}

\section{Introduction}\label{intro}
Consider the polynomials \(z_a(T)=(1+T^{1/a})^a-1\) for positive integers \(a\). To compare \(z_2\) and \(z_4\), write both in the same variable \(u=T^{1/4}\). Then
\[
       z_4-z_2=(1+u)^4-(1+u^2)^2=4u+4u^2+4u^3.
\]
Every coefficient is divisible by four, and the first is not divisible by eight. We say that the two polynomials have \emph{contact of depth two} at \(2\). In general, if \(b=ap^k\) with \(p\) prime and \(k>0\), the greatest common divisor of the coefficients of \(z_b-z_a\) is \(p^{1+v_p(a)}\). If neither index is a prime power times the other, the gcd is one.

We replace the integers by ideals. Two obstacles arise. Some ideals have no generator, and distinct ideals of the same norm may agree through many terms after reduction modulo a prime. We use matrices to represent the ideals and compute the first term that separates each pair. The construction uses commuting maps that reduce to Frobenius, the map raising each coordinate to the size of the residue field.

\paragraph{Two routes through the paper.}
Theorem~\ref{A} gives the contact rule. One route follows two nearby sections and asks which Taylor data can be prescribed together. Theorem~\ref{B} and Sections~\ref{sec:smith}--\ref{sec:sharp} give the local calculation. Section~\ref{sec:phase} applies it to a weighted sum over prime powers.

The other route starts from the algebra of all the coefficients (Theorem~\ref{C}). Sections~\ref{sec:common}--\ref{sec:range} can be read directly from its statement. We set small coordinates to zero and require the remaining coordinates in each interval to sum to zero. A change in the relative scales of the two real embeddings then reveals the angles of the surviving ideals. For the tests for zeros, start with the row calculation in Proposition~\ref{compareall}, then go directly to Sections~\ref{sec:variation}--\ref{sec:ray}.
\newpage
\subsection{Main results}
Let \(K\) be a number field with ring of integers \(\oa\), class number \(h_K\), and monoid \(\mathcal I\) of nonzero integral ideals. A letter \(v\) denotes both a prime ideal and its additive valuation with value group \(\ZZ\). Write \(q=\NN v\) and \(a=\NN\A\). For a vector \(T\) use \(T^{[u]}\) for coordinatewise powers. Valuations of series and matrices are minima over all coefficients or entries. The \emph{content} \(\ct\) of a series is the ideal generated by its coefficients. It plays the role of the coefficient gcd in the example above.

\begin{main}[Simultaneous sections]\label{A}
There is a commutative formal group over \(\oa\) of dimension \(l\le 2h_K\), with commuting endomorphisms \(F_{\A}\) satisfying
\[
 F_{\A}\circ F_{\B}=F_{\A\B},\qquad
 F_v(Z)\equiv Z^{[q]}\pmod v,\qquad
 U_{\A}\oa^l=\A\oa^l,\quad U_{\A}=dF_{\A}(0).
\]
One can take \(l=1\) if \(h_K=1\). For independent variables \(x_1,\ldots,x_l\) put
\[
       z_{\A}=\sum_{i=1}^l x_i F_{\A,i}(T^{[1/a]}).
\]
For every distinct pair the content is
\begin{equation}\label{contact}
 \ct(z_{\B}-z_{\A})=
 \begin{cases}
 v^{1+v(\A)} &\B=\A v^k,\ k\ge1,\\
 v^{1+v(\B)} &\A=\B v^k,\ k\ge1,\\
 \oa &\text{otherwise}.
 \end{cases}
\end{equation}
The minimum over coefficients can be certified at the finite degrees in Proposition~\ref{witness}.
\end{main}

For any finite set of labels choose a common multiple \(M\) of the norms. All sections belong to the same ring
\[
       R=\oa[[T_1^{1/M},\ldots,T_l^{1/M}]][x_1,\ldots,x_l].
\]
Changing \(M\) by a multiple preserves the coefficient ideals. The \(x_i\) distinguish components and have degree zero. We measure divisibility at \(vR\), the prime obtained by reducing the coefficients modulo \(v\).

For the second result, let \(D\) be a discrete valuation ring of characteristic zero and residue characteristic \(p\). Choose a generator \(\pi\) of its maximal ideal, normalize \(v(\pi)=1\) and put \(e=v(p)\). Put \(v(\Delta)=c>0\) and
\[
 C=D[Z]/(Z^r,(Z-\Delta)^s),\quad
 L_d=\len_D(C/\pi^d C),\qquad 1\le r\le s .
\]
A jet of length \(r\) records the first \(r\) Taylor coefficients, starting with the constant term. At the two centers \(0,\Delta\), the module \(C\) measures which pairs of jets cannot be obtained from one polynomial. The number \(L_d\) measures this obstruction modulo \(\pi^d\). For example, for two values alone (\(r=s=1\)) it is \(\min(c,d)\).

\begin{main}[Uniform truncation]\label{B}
For every integer \(d\ge0\), set
\[
 Q_d=\sum_{i=1}^r\min\{d,c(s-r+2i-1)\}.
\]
Then
\begin{equation}\label{linear}
              0\le L_d-Q_d\le e(r+s-1).
\end{equation}
Equality \(L_d=Q_d\) holds for all \(d\) if \(p>r+s-1\).
For \(p=2\), \(r=s=n=2^m\), \(m\ge1\), \(c\ge e\), and \(d=cn\), one has
\[
                 L_{cn}=\frac{3cn^2}{4}+\frac{en}{2}.
\]
In particular the order of the error in \eqref{linear} cannot be reduced uniformly to \(o(r+s)\), even for \(D=\ZZ_2\) and \(c=1\).
\end{main}

Theorems~\ref{A} and \ref{B} interact through a single evaluation map. On two sufficiently short norm intervals every residue class of sections at \(vR\) has at most two members. Theorem~\ref{B} then applies locally with the exact contact of Theorem~\ref{A}. At each prime power the error is controlled by the smaller of the two thicknesses. Corollary~\ref{aggregate} controls the sum of truncation errors with no dependence on the location of the upper interval.

\paragraph{What the volume estimates say.}
Consider ideals with norm $b$ between $X$ and $3X/2$. If the coordinates up to $Y$ vanish, the angular sum runs over ideals whose prime factors all have norm at least $b/Y$. The sum equations introduce a separate error. There are two useful comparisons.
\begin{itemize}
\item At $Y=1$ only prime ideals contribute. In each prime coordinate choose a shortest line before imposing the sums. For $m\le\sqrt X/48$ intervals, the average gain in log volume from allowing arbitrary sublattices is $O(m^2/(X\log X))$. Theorem~\ref{gain} gives the main term. Corollary~\ref{many} extends the mean estimate to $m\le X^{2/3}/\log X$ and gives the leading constant $\sqrt2/\log^3(1+\sqrt2)$ when $m$ tends to infinity.
\item Starting at $Y=X$, lower the cutoff to $X/(\log X\log\log X)^2$. At every step the deviation from the angular mean is $O_\delta(X^{1/2+\delta})$ for every $\delta>0$. Theorem~\ref{D} also gives a wider range with a larger error. Already at $Y=\sqrt X$ only primes would remain. We have no such estimate there.
\end{itemize}
The first comparison controls the choice of sublattice. The second concerns cancellation among different ideals. Even an exact solution of the first problem would leave the second one open.

\paragraph{Why two cutoffs?}
Write $X=T^2$ and $c=\sqrt{3/2}$. Delete labels divisible by primes of norm at most $T$. Increasing the cutoff from $T$ to $cT$ picks out the products of two primes in the same interval $(T,cT]$. This is the key to the last part of the paper.
\begin{itemize}
\item Theorem~\ref{variation} bounds the total error introduced by $r$ fixed sum equations by $O(r\log X)$, independently of how many times the cutoff changes.
\item Theorem~\ref{four} uses multiplication by $3+\sqrt2$ to compare two metrics. Each positive power of the character contributes a square with a positive coefficient. Thus one inequality for four lattice degrees tests all those powers.
\item Theorem~\ref{ray} uses a pair of ideals and a shared integer to handle complex prime sums. It gives a separate test for each number field and modulus.
\end{itemize}

\subsection{Relation to earlier work}
The motivating examples are restrictions along a Frobenius graph in OpenAI \cite[Ch.~9]{OA} and the two branches of a cyclotomic intersection in Le Blanc \cite{LB}. Our sections are formal power series. We measure their contact at finite primes.
Honda's constructions from matrix \(L\)-series, discussed by Childress and Grant \cite{CG}, and Hazewinkel's functional equation lemma \cite{Haz} provide precedents for passing from a logarithm to an integral formal law. The ideal-indexed commuting lifts use the language of Borger and de Smit \cite[\S1]{BdS}. We give the integrality proof since the linear maps in it need not commute with coordinatewise powers.

Uramoto \cite[Lemma 3.1 and Proposition 2]{Ura} proves a congruence for generalized Witt components. In the base-field case it gives precisely the exponent \(1+v(\A)\) for the step from \(\A\) to \(v\A\). Our question is whether a \emph{single family} arising from a finite-dimensional formal group realizes exact equality at every step, separates all other pairs and retains the linear action of each ideal. We make no novelty claim for the congruence exponent. Theorem~\ref{C} identifies the algebra generated by the coefficient functions on each finite set. Proposition~\ref{index} quantifies the loss when only a single element is used.

After localization the congruences along one chain are the generalized splines on a path with edge ideals, as in Gilbert, Polster and Tymoczko \cite[Theorem 4.1]{GPT}. Their elementary basis is useful for interpreting the index. The point of Theorem~\ref{C} is to produce the generators from the same formal action at every place.

The full jet determinant is the classical confluent Vandermonde determinant, as in \cite{GV}. The binomial minor used below is a specialization of the product in \cite[eq.~(4)]{GPX}. The binomial matrices also occur in work on plane partitions and their cokernels \cite{Kup}. The issue for \eqref{linear} is to compare the valuation of that particular minor to the minimum over \emph{all} minors and then pass through every truncation. A periodicity argument removes a logarithmic factor from a termwise factorial estimate. The sharp example requires a separate lower bound for all minors.

Le Blanc \cite[\S\S15, 19.1]{LB1} relates logarithmic indices to the von Mangoldt function over the integers. Our change of coordinates is ordinary divisor inversion applied to the lattice of Theorem~\ref{C}. For degrees and slopes see Bost and Chen \cite[\S1.2]{BC}. We maximize over integer sublattices, including lines that need not be modules over the ring of integers. The calculation specific to our sum equations is the cost of optimizing these lines near a tie. For the distribution of prime ideals in real quadratic regions see Baier and Roy \cite{BR}. Our square-root estimate concerns ideals with small factors excluded, with an explicit limit on the exclusion threshold. Song \cite{Song} studies contact in theta-jet lattices of CM elliptic curves at a fixed place. Our jets record polynomial interpolation at two sections.

The covolume inequality used in Section~\ref{sec:variation} goes back to Stuhler, see \cite[Lemma 2.4]{RS} for primitive sublattices. We use the two resulting monotone quantities to control a changing integral image. Rudnick and Waxman \cite{RW} study the variance of Gaussian prime angles. Here a fixed arc in a real quadratic field comes from an integral change of metric. For the group of Hecke characters see Molin and Page \cite{MP}. Xie \cite{Xie} studies representation by prime products in narrow ray classes. In our application the ordered products measure squared prime sums, including infinite-order characters.

Goel \cite[\S2]{Goel} uses simultaneous inequalities on disjoint intervals for algebraic Weil parameters. The real parameters $\pm\pi/\log(1+\sqrt2)$ used here are outside that algebraic setting. Duchet-Annez \cite{DA} studies compatibility of ordered lattice modifications. Our sum equations stay fixed as the coordinate ideals change. Neither comparison supplies the prime sum estimate required here.

\section{Representing ideals by matrices over the ring of integers}\label{sec:lattice}
We first construct integral matrices \(U_{\A}\), with \(U_{\oa}=1\), satisfying
\begin{equation}\label{image}
       U_{\A} U_{\B}=U_{\A\B},\qquad U_{\A}\oa^l=\A\oa^l .
\end{equation}
This lets us use ideals even when no single element generates them.

\begin{lemma}\label{lattice}
Matrices satisfying \eqref{image} exist in dimension \(2h_K\) and in dimension one for a principal ideal domain. In any free realization the exponent of \(\cls(K)\) divides \(l\).
\end{lemma}
\begin{proof}
Choose integral representatives \(I_g\) for \(g\in\cls(K)\), with \(I_1=\oa\). The group of principal fractional ideals is a subgroup of the free abelian group of fractional ideals. It is free, so one can choose a multiplicative section \(\sigma\) of the principal ideal map. On \(E=\bigoplus_g I_g\), send the component \(I_g\) into \(I_{g'}\) by multiplication by
\[
        u_{\A,g}=\sigma(\A I_{g'}/I_g),\qquad
        g'=g[\A]^{-1}.
\]
Its image is \(\A I_{g'}\). The intermediate ideal cancels in the product of two such multipliers, proving multiplicativity. This proves the assertion on \(E\) and gives the one-dimensional case.

The determinant class of \(E\oplus E\) is \(\prod_g g^2=1\), by pairing classes with their inverses. The Steinitz classification makes \(E\oplus E\) free. Concretely, use \(I\oplus J\simeq\oa\oplus IJ\) repeatedly, obtained for coprime representatives by splitting the addition map to \(\oa\) with kernel isomorphic to \(IJ\). A fixed basis gives \eqref{image}. Conversely, taking top exterior powers of \eqref{image} gives \((\det U_{\A})=\A^l\) for every \(\A\).
\end{proof}

The same argument gives rank \(h_K\) when \(\prod_{g\in\cls(K)}g=1\), since then \(E\) itself is free. In particular this holds for odd class number.

Locally \(U_v=\pi B_v\) over \(\oa_v\), where \(\pi\) is a local uniformizer and \(B_v\) is invertible over \(\oa_v\). Every \(U_{\A}\) is invertible over \(K\), and its image determines \(\A\). We may use any representation satisfying \eqref{image} in the remainder of the paper.

\begin{example}[A minimal rank at class number two]\label{ranktwo}
Take \(K=\QQ(t)\), \(t^2=-5\), and \(P=(2,1+t)\). The norm equation \(x^2+5y^2=2\) has no integral solution, while \(P^2=(2)\). The Minkowski bound \(2\sqrt{20}/\pi<3\) and uniqueness of the prime above \(2\) give class number two. Put
\[
 U=\begin{pmatrix}1+t&2\\3-t&-1-t\end{pmatrix}.
\]
The entries lie in \(P\), \(U^2=2I\), and \(\det U=-2\). Equality of indices gives \(U\oa^2=P\oa^2\). For each prime \(v\) choose \(\beta_v\in K^\times\) and \(j_v\in\{0,1\}\) with \(v=(\beta_v)P^{j_v}\). Assign \(U_v=\beta_v U^{j_v}\), with \(U_P=U\), and extend multiplicatively. These matrices commute, have the required images and are integral because their images are integral. Lemma~\ref{lattice} proves minimality in this example.
\end{example}

\section{Constructing the formal group}\label{sec:formal}
A formal group law here is a rule for adding vectors by power series. A change of variables called the logarithm turns this rule into ordinary addition over \(K\). The issue is to show that the rule in the original variables has integral coefficients.

For \(l\) variables \(Z\), define a vector logarithm over \(K\) by
\begin{equation}\label{log}
    \LL(Z)=\sum_{\A\in\mathcal I} U_{\A}^{-1} Z^{[\NN\A]},
    \qquad F_{\A}=\LL^{-1}\circ U_{\A}\circ\LL .
\end{equation}
The inverse denotes composition. Each degree has only finitely many contributions and the linear term is the identity. The group law over \(K\) is
\(\FF(X,Y)=\LL^{-1}(\LL(X)+\LL(Y))\).
The endomorphisms in \eqref{log} commute and have the desired differentials. The argument below applies to ramified places and non-scalar \(B_v\). We use \(\oa_v\) for the valuation ring of the completion, with \(v(\pi)=1\).

\begin{lemma}[Local integrality]\label{integral}
At a finite place \(v\), the law \(\FF\) and its inverse are integral. If an integral local matrix \(B\) commutes with \(U_v\), then \(F_B=\LL^{-1}\circ B\circ\LL\) is integral at \(v\). Moreover
\[
                          F_v(Z)\equiv Z^{[q]}\pmod v .
\]
\end{lemma}
\begin{proof}
Use the valuation ring \(\oa_v\). Set
\[
 G(Z)=\LL(Z)-U_v^{-1}\LL(Z^{[q]}),\qquad
 Df(Z)=f(Z)-U_v^{-1} f(Z^{[q]}).
\]
Indices divisible by \(v\) cancel in \(G\). Every remaining \(U_{\A}\) is a local unit matrix by \eqref{image}, so \(G\) is integral. Iteration gives
\begin{equation}\label{expan}
             \LL(Z)=\sum_{j\ge0} U_v^{-j}G(Z^{[q^j]}).
\end{equation}
Suppose \(S,T\) are integral vector series in any finite number of variables, with zero constant terms. If \(S\equiv T\bmod\pi\), then
\(S^{[q^j]}\equiv T^{[q^j]}\bmod\pi^{j+1}\).
Indeed taking \(q\)-th powers raises the precision by at least one, by the binomial theorem. Write \(U_v=\pi B_v\) with \(B_v\) invertible over
\(\oa_v\), by \eqref{image}. Multiplication by \(U_v^{-j}\)
loses at most \(j\) powers of \(\pi\) entry by entry. The
\(j\)-th difference in \eqref{expan} therefore lies in
\(\pi\oa_v[[Z]]^l\) even at a ramified place. Consequently
\begin{equation}\label{iso}
   S\equiv T\pmod\pi
        \quad\Longleftrightarrow\quad
   \LL(S)-\LL(T)\in\pi\oa_v[[Z]]^l .
\end{equation}
For the converse, suppose the first disagreement modulo \(\pi\)
is in total degree \(n\). Write \(S_{<n}\) for the truncation
and \([S]_n\) for the homogeneous part. Over the fraction field,
\[
 [\LL(S)-\LL(S_{<n})]_n=[S]_n .
\]
Any nonlinear monomial involving a discarded term has degree at
least \(n+1\), regardless of its denominator. Apply the same identity
to \(T\). The forward implication for the two truncations gives a
contradiction in degree \(n\).

For integral \(S\), the identity
\[
 D(\LL(S))=G(S)+U_v^{-1}\big(\LL(S^{[q]})-\LL(S(Z^{[q]}))\big)
\]
has integral right side by \eqref{iso}, since the residue field has \(q\) elements. Conversely if \(f(0)=0\) and \(Df\) is integral, solve \(\LL(S)=f\) by total degree. Given an integral solution \(S_{<n}\) through degree \(n-1\),
set \(R=f-\LL(S_{<n})\). Then \(DR\) is integral by the forward
direction and \([DR]_n=[R]_n\), since \(qn>n\). Taking
\([S]_n=[R]_n\) extends the solution by the displayed identity.
This starts with \(S_{<1}=0\).

Apply this criterion to \(\LL(X)+\LL(Y)\), \(-\LL(X)\), and \(B\LL(X)\). For the last application \(D(B\LL)=BG\) by commutation with \(U_v\). Finally
\(\LL(F_v(Z))-\LL(Z^{[q]})=U_v G(Z)\), so \eqref{iso} gives the claimed reduction.
\end{proof}
All the \(U_{\A}\) meet the commutation condition at every place. Intersecting the finite valuation rings proves global integrality. For \(K=\QQ\), take \(U_{(a)}=a\). Then \(\LL(Z)=-\log(1-Z)\) and \(F_{(a)}(Z)=1-(1-Z)^a\). Replacing \(F_{(a)}(Z)\) by \(-F_{(a)}(-Z)\) before substituting the norm root gives the polynomials of the introduction. This coordinate change preserves the differentials and the Frobenius reductions used below.

\section{Finding the first coefficient that detects contact}\label{sec:content}
Give \(T_i^{1/M}\) degree \(1/M\). Write \(\first\) for least total degree after reduction to the residue field. For a nonzero series \(H\) define
\[
 \delta_v(H)=\first\big(\overline{\pi^{-v(H)}H}\big).
\]
The minimum defining \(v(H)\) is attained. The number \(\delta_v(H)\) records the first coefficient that attains it. For vectors we take the minimum over the components, equivalently the order after pairing with the indeterminates \(x_i\). Put
\[
     \A_0=\A v^{-v(\A)},\quad \B_0=\B v^{-v(\B)},\quad
     a_0=\NN\A_0,\quad b_0=\NN\B_0 .
\]

\begin{prop}[Witness degrees]\label{witness}
For \(H=z_{\B}-z_{\A}\) and distinct labels, the following list is exhaustive.
\begin{enumerate}
\item If \(a_0\ne b_0\), then \(v(H)=0\) and \(\delta_v(H)=1/\max(a_0,b_0)\).
\item If \(a_0=b_0\) and \(\A_0\ne\B_0\), let \(j=v(U_{\B_0}-U_{\A_0})\). Then \(v(H)=0\) and \(\delta_v(H)=q^j/a_0\).
\item If \(\B=\A v^k\) with \(k\ge1\), then \(v(H)=1+v(\A)\) and \(\delta_v(H)=1/(a q)\). The formula is symmetric after interchanging the labels.
\end{enumerate}
\end{prop}
\begin{proof}
We work with the vector sections before taking their linear combination. Modulo \(\pi\) the factors of \(v\) in the label can be removed. In fact, composing \(F_{\A_0}\) with \(F_v^{\circ v(\A)}\) replaces the input \(T^{[1/a]}\) upon reduction by \(T^{[1/a_0]}\). The remaining differential is invertible modulo \(v\). This gives the first case.

In the second case \(V=U_{\B_0}-U_{\A_0}\ne0\) by \eqref{image}. Write \(V=U_v^j B\), where \(B\) is integral locally, commutes with \(U_v\), and is nonzero modulo \(\pi\). The formal group difference of the two maps on the same argument is \(F_V=F_v^{\circ j}\circ F_B\). Its reduction has first degree \(q^j\) in that argument by Lemma~\ref{integral}. The ordinary difference has the same order. Indeed \(\FF(X,-_{\FF}Y)\) is a matrix times \(X-Y\), with matrix equal to the identity at the origin, by substituting \(X=Y+W\). Substitution of the common root gives the stated degree.

For the third case write \(F=F_v\), so
\[
 F(Z)=Z^{[q]}+\pi H_1(Z),\qquad dH_1(0)=B_v .
\]
For every \(k\ge1\) one has
\begin{equation}\label{second}
 F^{\circ k}(Z)-Z^{[q^k]}
             \equiv\pi H_1(Z^{[q^{k-1}]})\pmod{\pi^2}.
\end{equation}
Indeed the outer \(q\)-th power modulo \(\pi^2\) depends only on its input modulo \(\pi\), and in the remaining term the factor \(\pi\) permits the same substitution. Substitute \(Z=T^{[1/(a q^k)]}\). The two sides being compared are now \(F^{\circ k}(Z)\) and \(T^{[1/a]}\). Their difference has valuation exactly one and first witnessing degree \(1/(a q)\).

It remains to apply \(F_{\A}\) to both inputs. The factor \(F_{\A_0}\) preserves the valuation and witnessing degree, since the matrix multiplying their difference has invertible constant part. Each remaining \(F_v\) raises the valuation exactly once and preserves the degree. To check the latter assertion put \(S-T'=\pi^i W\) with \(i\ge1\) and \(\bar W\ne0\), all input series having zero constant term. Expansion gives
\[
 \frac{F(S)-F(T')}{\pi^{i+1}}
 \equiv
 \overline{(dF)(T')/\pi}\,\bar W
       +\mathbf{1}_{q=2,\,i=1}\bar W^{[2]}\pmod\pi .
\]
The derivative matrix divided by \(\pi\) is integral with invertible constant term \(B_v\). The possible square term has strictly larger total degree. In particular it cannot cancel the first nonzero homogeneous part at residue characteristic two. This proves all three assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
Lemmas~\ref{lattice} and \ref{integral} give the common action. Proposition~\ref{witness} shows that a positive valuation occurs precisely when the stripped ideals agree. For a distinct pair this is possible at at most one prime, with the indicated exponent. Factorization of the content ideal gives \eqref{contact}.
\end{proof}

\begin{cor}[A finite test]\label{finite}
For a fixed pair, choose one nonzero entry \(b\) of \(U_{\B}-U_{\A}\) if \(a=\NN\B\). It suffices to test primes dividing \(a\,\NN\B\), and in the equal-norm case also the primes dividing \((b)\). At each such prime it suffices to expand both sections through the degree in Proposition~\ref{witness}, inclusive.
\end{cor}
\begin{proof}
Outside that finite set, either the lower of the two initial degrees already separates the reductions or the chosen entry does. For a tested place the coefficient ideal stabilizes at its first witnessing degree. A cutoff of normalized degree \(u\) requires ordinary input degrees through \(\lfloor au\rfloor\) and \(\lfloor(\NN\B)u\rfloor\), respectively.
\end{proof}

\begin{example}[Delayed separation]\label{delay}
In Example~\ref{ranktwo} take \(v=(t)\), \(q=5\). Put \(\D_\pm=((1\pm t)/2)P\), the two integral prime ideals of norm three, and use \(U_{\D_\pm}=(1\pm t)U/2\). Their difference is \(tU\), of valuation one at \(v\). For \(\A=v\D_+\), \(\B=v\D_-\), removal of the common \(v\) leaves distinct ideals of equal norm. Their sections first differ modulo \(v\) in degree \(5/3\), or degree \(25\) in \(T^{[1/15]}\). Retaining only degrees through \(16\) would give a spurious contact. The same delay occurs if exactly one label is multiplied by \(v\).
\end{example}

\paragraph{What divisibility alone explains.}
For any nonzero integral ideal \(\D\) and \(b\in\D\) the scalar sequence \(w_{\A}=b\,\mathbf{1}_{\D\mid\A}\) satisfies \(w_{\A v}-w_{\A}\in v^{1+v(\A)}\). A change of value forces \(v(\D)=1+v(\A)\). Even these elementary sequences witness optimal divisibility one pair at a time, by choosing \(\D=v^{1+v(\A)}\) and \(v(b)=1+v(\A)\). For distinct stripped ideals a divisor of just one of them also separates their values with \(v(b)=0\). This illustrates why the simultaneous formal action and the degrees in Proposition~\ref{witness} matter beyond the abstract congruence.

\section{Coefficient functions and Witt congruences}\label{sec:witt}
Fix a monomial and read its coefficient across all ideals. This gives a list of integers in \(\oa\). We ask whether sums and products of such lists can realize every pattern allowed by the contact rule on a finite set.

For a rational multi-index \(\alpha\ge0\) and \(1\le i\le l\), define
\[
 w_{i,\alpha}(\A)=[T^\alpha] F_{\A,i}(T^{[1/\NN\A]}),
\]
assigning zero to absent monomials. In ghost coordinates the generalized Witt ring with base and coefficients \(\oa\) is
\[
 \mathcal W=\left\{u\in\prod_{\A\in\mathcal I}\oa:
       u_{\A v}-u_{\A}\in v^{1+v(\A)}
       \text{ for all }\A,v\right\}
\]
by Uramoto \cite[Proposition 2, (3.17)]{Ura}. We add and multiply these lists coordinate by coordinate. For a nonempty finite set \(S\subset\mathcal I\) let \(\mathcal W_S\) be the set of tuples in \(\oa^S\) with
\[
 u_{\A v^k}-u_{\A}\in v^{1+v(\A)}
       \quad\text{whenever } \A,\A v^k\in S,\quad k\ge1.
\]
In particular the intermediate labels can be absent.

\begin{main}[Finite projections]\label{C}
The \(\oa\)-algebra generated by the restrictions of the \(w_{i,\alpha}\) to \(S\) equals \(\mathcal W_S\), and this is the image of \(\mathcal W\) on \(S\). Thus the coefficient functions generate a dense subalgebra of \(\mathcal W\) in the product of the discrete topologies.
\end{main}
\begin{proof}
Theorem~\ref{A} puts each coefficient function in \(\mathcal W\). Telescoping shows that restrictions of \(\mathcal W\) lie in \(\mathcal W_S\). Let \(E\) denote the algebra generated on \(S\). To prove the reverse inclusion, localize \(E\subseteq\mathcal W_S\) at a prime \(v\) of \(\oa\). There are only finitely many pair conditions, so the localized module is specified by just the congruences at \(v\).

Group the labels by their stripped ideal \(\D\), prime to \(v\). Labels in different groups admit a coefficient whose values differ by a unit, by Proposition~\ref{witness}. The kernels of the two evaluation maps on the localized algebra are therefore comaximal, by subtracting the two constant values from that coefficient. Finite intersections of these kernels over different groups are again pairwise comaximal, by multiplication. The Chinese remainder theorem reduces the problem to one group.

Write this group in order as \(\D v^{j_1},\ldots,\D v^{j_m}\), with \(j_1<\cdots<j_m\). Its only necessary conditions are the consecutive congruences of depths \(1+j_i\), since these depths increase. For \(1\le i<m\), put
\[
                  t_i=1/((\NN\D)q^{j_i+1}).
\]
All coefficient functions of total degree \(t_i\) vanish on the first \(i\) labels because their initial degrees are larger. By the third case of Proposition~\ref{witness}, one of them has valuation exactly \(1+j_i\) on label \(i+1\), even if \(j_{i+1}>j_i+1\). Starting with a constant to match the first value, add a local multiple of each such function successively. The residual at the next coordinate is always divisible by the required power, so every tuple is obtained. Both modules lie in the finite module \(\oa^S\). The quotient \(\mathcal W_S/E\) vanishes at every maximal ideal, hence is zero. The last assertion follows by matching any finite set of coordinates.
\end{proof}

\subsection{The cost of using a single section}
For the common ring \(R\) attached to \(S\), put \(D_v=R_{vR}\), a DVR with valuation given by coefficient content. Indeed \(R\) is Noetherian, \(R/vR\) is a domain and \(vR\) becomes principal locally. Write \(B=\mathcal W_S\otimes_{\oa}D_v\). This is the subalgebra of \(D_v^S\) defined by the same chain congruences, by flatness over the Dedekind domain \(\oa\). Set \(z=(z_{\A})_{\A\in S}\in B\).

\begin{prop}[Optimal index]\label{index}
Among \(y\in B\) with distinct coordinates, the minimum of
\(\len_{D_v}(B/D_v[y])\) is attained by \(z\) and equals
\begin{equation}\label{deficit}
           \sum_{\text{chains at }v}\ \sum_{i=1}^{m-1}
                              (m-i-1)(1+j_i).
\end{equation}
In particular \(B=D_v[z]\) exactly when each chain contains at most two labels.
\end{prop}
\begin{proof}
The length of \(D_v^S/B\) is the sum of \(1+j_i\) over consecutive pairs, by taking successive differences in each chain. The first \(|S|\) powers starting with \(1\) span \(D_v[y]\) by the monic polynomial with roots the coordinates of \(y\). Their Vandermonde determinant gives the length of \(D_v^S/D_v[y]\) as the sum of pair valuations. Every earlier member \(i\) of a chain charges at least \(1+j_i\) for each of its \(m-i\) later partners. Theorem~\ref{A} gives equality for \(z\) and zero for all cross-chain pairs. Subtracting the two lengths gives \eqref{deficit}.
\end{proof}

For instance a chain of exponents \(0,1,2\) has deficit one. More generally, on a single chain the minimum number of algebra generators over \(D_v\) is \(m-1\). Indeed a basis consists of \(1\) and the vectors \(b_i\) equal to zero through position \(i\) and \(\pi^{1+j_i}\) thereafter. For \(i\le j\) one has \(b_i b_j=\pi^{1+j_i}b_j\). Modulo \(\pi B\) the span of the latter basis elements is a square-zero ideal, so the nonconstant parts of any algebra generators must span its \(m-1\) dimensions. The basis itself realizes the bound. This also explains why the next section uses two short intervals.

\section{Prescribing Taylor coefficients in two norm intervals}\label{sec:bands}
Let \(A,B\subset\mathcal I\) be finite sets whose norms lie respectively in
\[
             (Y,e^hY],\qquad (XY,e^hXY],
          \qquad 0<h<\log 2,\quad X>2 .
\]
Give each label a positive integer thickness \(r_{\A}\), omitting any zero thickness. Put \(w=\sum_{\A\in A\cup B}r_{\A}\). At each section, expand the same polynomial in the displacement \(Z\) and keep the first \(r_{\A}\) coefficients. This avoids division by factorials. Over the ring \(R\) of Theorem~\ref{A} the resulting map is
\begin{equation}\label{ev}
 R[Y']_{<w}\ \longrightarrow\
     \bigoplus_{\A\in A\cup B}R[Z]/Z^{r_{\A}},\qquad
 f\longmapsto \big(f(z_{\A}+Z)\bmod Z^{r_{\A}}\big)_{\A}.
\end{equation}
Write \(C\) for the cokernel, the target modulo the lists we can realize. We retain all the variables in the residue field of the discrete valuation ring \(D_v\) from Section~\ref{sec:witt}.

\begin{prop}[Paired jets]\label{pair}
At \(vR\) each single interval gives a surjection from the source in \eqref{ev}. For the joint evaluation one has
\begin{equation}\label{blocks}
 C_{vR}\simeq
 \bigoplus_{\substack{\A\in A,\ \B\in B\\\B=\A v^k,\ k\ge1}}
 D_v[Z]/(Z^{r_{\A}},(Z-(z_{\B}-z_{\A}))^{r_{\B}}).
\end{equation}
Consequently
\begin{equation}\label{cost}
 \sum_v\log(\NN v)\,\len_{D_v}C_{vR}
   =\sum_{\substack{\A\in A,\ \B\in B,\ v\\\B=\A v^k,\ k\ge1}}
          (1+v(\A))r_{\A} r_{\B}\log(\NN v).
\end{equation}
\end{prop}
\begin{proof}
Division by the monic product of the powers \( (Y'-z_{\A})^{r_{\A}}\) identifies the source with the corresponding polynomial quotient as a module. Distinct residue classes give comaximal factors. By Theorem~\ref{A}, members of one residue class form a chain of \(v\)-powers, so the norm ratio of distinct members is at least two. Each interval contributes at most one member. A singleton contributes no cokernel. For two members let \(I,J\) be their two powered linear ideals.
In \(D_v[Y']\) the distinct linear factors are relatively prime
as elements of a unique factorization domain, so \(I\cap J=IJ\).
They need not generate the unit ideal. The difference map from
the two quotients onto \(D_v[Y']/(I+J)\) has the simultaneous image
as kernel. Indeed representatives differing by \(i+j\), with
\(i\in I,\ j\in J\), can be made equal by subtracting \(i\) from
one and adding \(j\) to the other. Translating gives \eqref{blocks}.

In the first truncated polynomial ring multiplication by \((Z-\Delta)^s\), with \(r=r_{\A},s=r_{\B}\) and \(\Delta=z_{\B}-z_{\A}\), is triangular with diagonal \((-\Delta)^s\). Its cokernel has length \(rs\,v(\Delta)\). Insert \eqref{contact} and sum. Equivalently the determinant of \eqref{ev} is, up to sign, the product of the pairwise differences raised to the products of thicknesses. This follows by the monic basis formed by all earlier factors times the successive powers at the current node.
\end{proof}

The distinction between depth one and depth \(1+v(\A)\) is essential even with unit thicknesses. For \(K=\QQ\), a pair \(a=p^j,\ b=p^{j+1}\) contributes \((j+1)\log p\). Knowing the rank of the map modulo \(p\) only detects the presence of the pair.

\subsection{A finite linear presentation}
There is an elementary description of the same contacts that also clarifies the role of the formal group. Write \(S_{\A}=F_{\A}(T^{[1/a]})\) before pairing with \(x\). For the divisors of the chosen labels put
\[
  W_{\D}=U_{\D}^{-1}\sum_{\mathfrak e\mid\D}
                  \mu_K(\D/\mathfrak e) S_{\mathfrak e},
\]
where \(\mu_K\) denotes ideal Möbius inversion. The finite set of norms used already divides \(M\).

\begin{prop}\label{lin}
The \(W_{\D}\) are integral and have initial homogeneous part \(T^{[1/\NN\D]}\). Replacing the sections by the finite linear expressions
\[
        \widetilde z_{\A}=\sum_{\D\mid\A}
                          x^{\mathsf t}U_{\D} w_{\D}
\]
in independent vector variables \(w_{\D}\) preserves \eqref{contact}. Substitution \(w_{\D}=W_{\D}\) recovers the original sections and preserves all the local cokernel lengths in \eqref{blocks}, including their truncations.
\end{prop}
\begin{proof}
Fix \(v^j\parallel\D\), \(j>0\). In the Möbius sum only divisor exponents \(j\) and \(j-1\) occur, with opposite signs. Pairing them gives divisibility by \(\pi^j\) by \eqref{contact}. This cancels the only local denominator in \(U_{\D}^{-1}\). Only the term indexed by \(\D\) contributes to the least degree, giving the claimed initial part.

For the independent variables the valuation of the difference is the minimum \(v(\D)\) over the symmetric difference of the two divisor sets. If the stripped ideals differ, some divisor in this difference is prime to \(v\). Otherwise the minimum is one plus the smaller exponent. Möbius inversion gives the substitution statement. By Theorem~\ref{A} it introduces no extra pairwise valuation. For a pair over a discrete valuation ring one can rescale \(Z\) by a unit to replace \(\Delta\) by \(\pi^c\). Equivalently the valuations of the minors below depend only on \(c\) and the valuations of rational integers, the same in both models. Proposition~\ref{pair} now applies to both.
\end{proof}
The comparison concerns vertical lengths of these two-interval evaluations. It does not assert that specialization of arbitrary matrices preserves cokernels or their metrics.

\section{Measuring the obstruction at each cutoff}\label{sec:smith}
For the two centers of Theorem~\ref{B}, first prescribe the jet at \(\Delta\). The remaining freedom is to add a multiple of \((Z-\Delta)^s\). Its effect at zero is given by multiplication modulo \(Z^r\). Diagonalizing this map over \(D\) gives powers of \(\pi\), one for each independent obstruction. Write \(\lambda_1\le\cdots\le\lambda_r\) for the Smith exponents of multiplication by \((Z-\Delta)^s\) on \(D[Z]/Z^r\), and \(m_k=\sum_{i\le k}\lambda_i\), \(m_0=0\). Its matrix indexed from zero is
\[
             A_{ij}=\binom{s}{i-j}(-\Delta)^{s-i+j},
   \qquad 0\le i,j<r ,
\]
with zero entries for \(i<j\). If the two thicknesses are reversed, the substitution \(Z\mapsto\Delta-Z\) exchanges them and preserves all lengths. The sum \(m_k\) is the least valuation of a nonzero minor of order \(k\).

\begin{lemma}[Corner minor]\label{corner}
For \(1\le k\le r\), put \(b=r-k\). Then
\begin{equation}\label{minor}
 0\le m_k-ck(s-r+k)\le e\,v_p(P_k),\qquad
 P_k=\prod_{j=0}^{k-1}
           \frac{(s+j)!\,j!}{(b+j)!\,(s-b+j)!}.
\end{equation}
\end{lemma}
\begin{proof}
The exponent of \(-\Delta\) in every nonzero term of a given minor is \(ks-\sum i+\sum j\), summing the chosen indices. This is minimized by the last \(k\) rows and first \(k\) columns. The exponent there equals \(k(s-r+k)\) and the remaining determinant is
\[
        D_k(b)=\det_{0\le i,j<k}\binom{s}{b+i-j}=P_k.
\]
For clarity the last identity follows by condensation. The adjacent-minor identity gives
\[
 D_k(b)D_{k-2}(b)=D_{k-1}(b)^2-D_{k-1}(b-1)D_{k-1}(b+1).
\]
For $0<b<s$ the ratio of the subtracted product to the square telescopes to
\[
 \prod_{j=0}^{k-2}
 \frac{(b+j)(s-b+j)}{(b+j+1)(s-b+j+1)}
 =\frac{b(s-b)}{(b+k-1)(s-b+k-1)}.
\]
Its complement has numerator $(k-1)(s+k-1)$, exactly the ratio
$P_kP_{k-2}/P_{k-1}^2$ with $b$ held fixed. The cases \(k=0,1\) and \(b=0,s\) initialize the calculation. In particular the corner minor is nonzero. This gives both inequalities.
\end{proof}

\begin{lemma}[Cancellation over periods]\label{period}
For every \(1\le k\le r\),
\begin{equation}\label{periodbound}
 v_p(P_k)\le
     \sum_{\substack{j\ge1\\p^j\le s+k-1}}
                 \min\{k,r-k,\lfloor p^j/2\rfloor\}\ \le\ s+k-1 .
\end{equation}
\end{lemma}
\begin{proof}
Use Legendre's formula for each factorial in \eqref{minor}. At the level \(u=p^j\), the sum runs over \(0\le i<k\) of
\[
 f_u(i)=\left\lfloor\frac{s+i}{u}\right\rfloor
       -\left\lfloor\frac{s-b+i}{u}\right\rfloor
       -\left\lfloor\frac{b+i}{u}\right\rfloor
       +\left\lfloor\frac{i}{u}\right\rfloor .
\]
This is the difference \(g(i+s-b)-g(i)\), where
\(g(i)=\lfloor(i+b)/u\rfloor-\lfloor i/u\rfloor\).
The function \(g\) is periodic of period \(u\) and takes at most two consecutive integer values. Thus \(f_u\) takes values in \(\{-1,0,1\}\) and sums to zero over each full period. If \(t=k\bmod u\), the remainder has sum at most \(t\), and also at most \(u-t\) by completing the period. One more bound is useful when the two thicknesses differ.
Modulo \(u\) the function \(g\) exceeds its minimum on exactly
\(b\bmod u\) residues. The translated copy in \(f_u\) therefore
has at most \(b\bmod u\le b=r-k\) positive contributions in the
remainder. This proves the first bound. The sum of \(p^j/2\) through the largest power \(P\le s+k-1\) is \(p(P-1)/(2(p-1))\le P\). An empty sum is zero.
\end{proof}

The point of Lemma~\ref{period} is that small prime powers contribute only a partial period. Estimating the valuation of each factorial ratio separately would allow \(k\) contributions at every scale.

\begin{prop}[All levels]\label{levels}
For every integer \(d\ge0\) and any index \(k_d\) minimizing \(ck(s-r+k)+(r-k)d\) on the integers \(0\le k\le r\),
\[
 0\le L_d-Q_d\le
 e\sum_{\substack{j\ge1\\p^j\le s+k_d-1}}
            \min\{k_d,r-k_d,\lfloor p^j/2\rfloor\}.
\]
\end{prop}
\begin{proof}
The Smith decomposition gives
\begin{equation}\label{envelope}
 L_d=\sum_{i=1}^r\min(d,\lambda_i)
       =\min_{0\le k\le r}\big(m_k+(r-k)d\big).
\end{equation}
The sequence \(ck(s-r+k)\) has first differences \(c(s-r+2i-1)\), so the same minimum with these partial sums gives \(Q_d\). Use the lower estimate of Lemma~\ref{corner} at every \(k\), then the upper estimate only at \(k_d\), followed by Lemma~\ref{period}. For \(k_d=0\) both minima equal \(rd\).
\end{proof}
In particular if \(p>r+s-1\), every Smith exponent is exactly \(c(s-r+2i-1)\), by recovering the partial sums in Lemma~\ref{corner}. This proves the upper bounds and the equality assertion of Theorem~\ref{B}.

\section{Why a linear error is necessary at the prime two}\label{sec:sharp}
A large valuation of a corner minor alone need not give a lower bound on a determinantal divisor. Here we show that the error in the truncated length persists after minimizing over every minor and every order.

\begin{proof}[Proof of the last assertion of Theorem~\ref{B}]
Take \(r=s=n=2^m\), \(m\ge1\), \(p=2\), \(c\ge e\) and \(d=cn\). Write \(h=n/2\). The model minimum is at \(k=h\), and \(Q_{cn}=3cn^2/4\). At this index \(b=h\). For \(0\le i<h\), Legendre's formula \(v_2(j!)=j-s_2(j)\), with \(s_2\) the binary digit sum, gives
\[
 v_2\left(\frac{(n+i)!\,i!}{(h+i)!^2}\right)
     =2s_2(h+i)-s_2(n+i)-s_2(i)=1 .
\]
The corner therefore gives \(L_{cn}\le Q_{cn}+eh\).

For the reverse bound, take any nonzero term in any minor of order \(k\). Let \(w\) of its entries be strictly below the diagonal. Each of those entries includes an even binomial coefficient, since \((1+Z)^n=1+Z^n\) in characteristic two. Their row and column sets have size \(w\), so the sum of their exponents of \(\Delta\) is at least \(w^2\), by the index calculation of Lemma~\ref{corner}. The other \(k-w\) entries each have exponent \(n\). Including the truncation contribution \((n-k)cn\), the valuation is at least
\[
 c\{w^2+(k-w)n+(n-k)n\}+ew
       =Q_{cn}+c(w-h)^2+ew .
\]
This is at least \(Q_{cn}+eh\), since \(w-h\) is integral and \(c\ge e\). Summing terms cannot lower their minimum valuation. Taking \eqref{envelope} proves equality.
\end{proof}

\begin{example}
With \(n=4\), \(D=\ZZ_2\), \(\Delta=2\), the two-by-two corner determinant after removing the power of \(\Delta\) is \(20\). At \(d=4\) the model gives \(1+3+4+4=12\) and the actual length is \(14\). At full length both give \(16\). This example distinguishes the distribution of length across levels from the determinant of the whole map.
\end{example}

\section{Scaling the formula and summing over primes}\label{sec:sum}
Define a continuous profile
\[
               I(r,s,d)=\int_0^r \min\{d,c(s-r+2x)\}\dd x .
\]
Its midpoint sum with unit steps is \(Q_d\). The integrand is concave and linear except for at most one corner. If that corner is at fractional position \(u\) in a unit interval the error on it is \(c\min(u,1-u)^2\). Thus
\begin{equation}\label{cont}
          0\le L_d-I(r,s,d)\le e(r+s-1)+c/4 .
\end{equation}
For a fixed place and fixed contact, if \(r/n\to a\), \(s/n\to b\), \(d/n\to t\), this gives
\[
         \frac{L_d}{n^2}\ \longrightarrow\
         \int_0^a\min\{t,c(b-a+2x)\}\dd x .
\]
The \(O(1/n)\) error after division in \eqref{cont} is relative to the integral with the actual rescaled parameters. No rate of convergence of the parameters is implicit. Differences of two levels give the corresponding interval lengths.

\begin{cor}[Sum over finite places]\label{aggregate}
In the setting of Proposition~\ref{pair}, let \(r_{\A}\le n\) for all labels, and choose arbitrary levels \(d_v\ge0\). Let \(Q_v\) be the sum of the corresponding discrete profiles \(Q_{d_v}\) over the blocks at \(v\), using the smaller thickness first. Write \(\psi(u)=\sum_{p^j\le u,\ j\ge1}\log p\) over rational
prime powers. Then
\[
\begin{aligned}
 0&\le\sum_v\log(\NN v)
       \left(\len_{D_v}(C_{vR}/\pi_v^{d_v}C_{vR})-Q_v\right)\\
 &\le [K:\QQ]\,\psi(2n-1)\sum_{\A\in A}\lfloor r_{\A}/2\rfloor .
\end{aligned}
\]
In particular the error is \(O_K(n\sum_{\A\in A}r_{\A})\) uniformly
in \(X,Y\), the contact depths and the truncation levels. If all
lower labels have thickness one, the profiles are exact at every level.
\end{cor}
\begin{proof}
Only places above primes \(p\le 2n-1\) can contribute an error by Theorem~\ref{B}. At a fixed place every lower label has at most one upper partner, by the short interval condition. For each such pair, every summand of Proposition~\ref{levels}
is at most \(\min(k_d,r-k_d)\le\lfloor r_{\A}/2\rfloor\), since
\(r\) is the smaller thickness. Sum over rational prime powers and use
\(\sum_{v\mid p}v(p)\log\NN v=[K:\QQ]\log p\).
Chebyshev's estimate gives the stated order of magnitude. If each lower thickness is one, the right side vanishes.
\end{proof}
The discrete comparison is useful here because the bound is independent of \(c\). Replacing \(Q_v\) with integrals at every place first would also require summing the rounding terms in \eqref{cont}.

\section{Recovering a weighted sum over prime powers}\label{sec:phase}
A unitary Hecke character assigns a complex number of absolute value one to each ideal prime to its conductor, compatibly with multiplication and with a prescribed rule on principal ideals. The contact depths locate the prime powers. To assign the character values as well, we need the first terms of the sections.

The initial homogeneous part of \(z_{\A}\) recovers \(U_{\A}\) from the coefficients of \(x_i T_j^{1/a}\). In the class basis of Lemma~\ref{lattice} it therefore recovers each multiplier \(u_{\A,g}\). For a Hecke character \(\chi\) choose the class representatives prime to its finite conductor \(\f\). For \((\A,\f)=1\) we have
\[
     \chi(\A)=\chi((u_{\A,g}))\frac{\chi(I_g)}{\chi(I_{g'})}.
\]
This uses the values on principal ideals and finitely many class constants.

Take \(K=\QQ(\sqrt2)\). Its ring of integers is norm Euclidean by rounding both coordinates. Its units are generated by \(-1\) and \(\varepsilon=1+\sqrt2\). Indeed, if \(1<\alpha<\varepsilon\) were a unit in the first embedding, the coefficient of \(\sqrt2\) would be a positive integer at most \((\alpha+\alpha^{-1})/(2\sqrt2)<1\). Let \(\tau=\pi/\log\varepsilon\), use a prime for conjugation, and define
\[
 \xi((\alpha))=\exp\!\left(i\tau\log|\alpha/\alpha'|\right).
\]
The units disappear from this expression. The resulting unitary Hecke character has trivial finite conductor and opposite real frequencies. The ratio of the two conjugates of \(3+\sqrt2\) has nonzero ideal valuations over \(7\), so no positive power of the ratio is a unit. A root of unity as its character value would force such a power to equal an even power of \(\varepsilon\). Thus \(\xi\) has infinite order. A pure unitary norm power trivial on \((2)\) and \((3)\) is trivial everywhere since \(\log 2/\log 3\) is irrational. In dimension one the ratio of the initial coefficients for \(\B=\A v^k\) recovers the phase \(\xi(v)^k\) by the displayed formula.

\subsection{Cancelling the unweighted sum by subtraction}
Put \(T_0=X^{1/3}\), with \(X\) sufficiently large in terms of \(h\). Let \(\mathcal C\) be a nonempty subset of the ideals with norms in \((T_0,2T_0]\). At each \(Y\in[T_0 e^{-h},2T_0]\) take the lower interval restricted to \(\mathcal C\), and the entire upper interval of Section~\ref{sec:bands}. For \(\omega\) uniform on \(\{1,i,-1,-i\}\), use the profiles
\[
       a_\omega(\A)=\frac{1+\Re(\omega\xi(\A))}{2},\qquad
       b_\omega^\pm(\B)=\frac{1\pm\Re(\omega\xi(\B))}{2}.
\]
Let \(J^\pm(Y)\) be the expectation of the right side of \eqref{cost} with \(r_{\A}r_{\B}\) replaced by \(a_\omega(\A)b_\omega^\pm(\B)\). This is a limit of actual normalized lengths. Multiply the profiles by \(n\), round down, omit zero rows, divide the length by \(n^2\), and let \(n\) grow. For fixed \(X\) the labels lie in a finite set, so this limit also passes under the integral below. Both signs use the same sections and the same rotation.

Write
\[
 \mathcal L^\pm(X)=
 \frac{\ds\int_{T_0 e^{-h}}^{2T_0}J^\pm(Y)\dd Y/Y^2}
      {\ds\sum_{\A\in\mathcal C}1/\NN\A},\qquad
 g_h(u)=\int_0^h e^x\mathbf{1}_{(0,h)}(x+u)\dd x .
\]
For \(\eta=1,\xi\) set
\[
 P_\eta(X)=\Re\sum_{v,\ k\ge1}\log(\NN v)\,\eta(v)^k
                     g_h\!\left(\log\frac{(\NN v)^k}{X}\right).
\]
\begin{prop}[Two positive averages]\label{reading}
Uniformly in the choice of \(\mathcal C\),
\begin{equation}\label{profiles}
 \mathcal L^\pm(X)=\tfrac14 P_1(X)\ \pm\ \tfrac18 P_\xi(X)
                           +O_h(\log(2X)).
\end{equation}
In particular \(4(\mathcal L^+-\mathcal L^-)\) recovers \(P_\xi\) to this accuracy without a prime ideal theorem.
\end{prop}
\begin{proof}
Averaging the profiles gives \(1/4\pm\Re(\xi(v)^k)/8\) on the indicated pair. For fixed \(\A\) substitute \(x=\log(\NN\A/Y)\). The interval conditions give exactly \(g_h(\log((\NN v)^k/X))/\NN\A\) in the integral after reversing orientation. This accounts for the \(1\) in \(1+v(\A)\).

For the extra depth, the admissible log interval has length \(2h<2\log2\), so at most two exponents per prime ideal occur after integration. Each profile and the window are bounded in terms of \(h\). For a fixed lower label the extra charge, apart from the factor \(1/\NN\A\), is therefore bounded by a constant times
\[
        2\sum_v v(\A)\log(\NN v)=2\log(\NN\A)\le 2\log(2T_0).
\]
The normalization takes a weighted mean of these bounds.
\end{proof}

This order is attained for sparse lower sets. Let \(v=(\sqrt2)\), \(X=2^{3m-1}\) and \(\mathcal C=\{v^m\}\). Then \(T_0<2^m\le 2T_0\). Only \(v\) contributes an extra depth, and only \(k=3m-1\) lies in the window for \(v\). The excess in either sign is at least \(m(\log2)g_h(0)/8\). Thus a uniform bound for arbitrary lower sets must allow a logarithm. This statement concerns the error with the scalar sum \(P_1\) retained exactly.

\subsection{What remains to be estimated}
Fix \(1/2\le\theta<1\). A one-sided estimate
\begin{equation}\label{target}
 \mathcal L^-(X)\le \tfrac14 P_1(X)+ C_{h,\delta} X^{\theta+\delta}
\end{equation}
for every \(\delta>0\) and all sufficiently large real \(X\) would exclude zeros of \(L_K(s,\xi)\) in \(\Re s>\theta\) at every height. Indeed \eqref{profiles} gives \(P_\xi(X)\ge-C'_{h,\delta}X^{\theta+\delta}\). The Mellin integral of \(P_\xi\) against \(X^{-s}\dd X/X\) on \((0,\infty)\) equals, for \(\Re s>1\),
\[
 \left(\int_0^h e^{su}\dd u\right)
 \left(\int_0^h e^{(1-s)u}\dd u\right)
 \frac12\sum_{\eta=\xi,\bar\xi}\frac{-L_K'}{L_K}(s,\eta).
\]
Indeed the substitution \(u=\log((\NN v)^k/X)\) and then \(y=x+u\) separates the two integrals over \((0,h)\). The two integral factors are nonzero in the open strip and positive on the real axis there. The part below one is entire since the sum vanishes near zero. Use the standard analytic continuation and nonvanishing on \(\Re s=1\) for non-norm Hecke characters \cite{Tate,IK}.

Fix \(b=\theta+\delta<1\). Add \(C X^b\) on \([1,\infty)\), increasing the constant to make the integrand nonnegative. A finite abscissa of convergence larger than \(b\) would be a real singularity. Indeed, continuation across that point would give a Taylor expansion to its left from a nearby real point on the right. All terms of this expansion in the leftward displacement are nonnegative logarithmic moments, contradicting the abscissa by monotone convergence. At a possible real zero of either Hecke function the logarithmic derivative with its minus sign contributes minus the multiplicity. The other factors are positive and \(C/(s-b)\) is regular there. Thus any real singularity above \(b\) has negative residue, impossible for a nonnegative integral approached from the right. Thus the transform is holomorphic for \(\Re s>b\). A zero there in the strip would give a pole because the two multiplicities add. Let \(\delta\) tend to zero.

The local argument alone bounds the averaged weight by \(3/8\) per pair. The coefficient needed in \eqref{target} is \(1/4\). Exact finite contact and the sharp truncation estimate leave that difference unresolved. The application is a representation of a sum, with no new zero-free half-plane asserted.

\section{From divisibility to a common lattice}\label{sec:common}

The construction in Section~\ref{sec:phase} assigns an angle to a
pair of labels. We now keep the same integral coordinates and vary
one real parameter in the metric. No prime has to be marked before
the restrictions are imposed. The first step works over any number field.

\subsection{A change of coordinates}
Let $S$ be a finite nonempty set of ideals closed under divisors.
Order the labels by increasing norm, breaking ties arbitrarily. Put
\[
 Z_{\B,\A}=\mathbf1_{\A\mid\B},\qquad U=Z^{-1},\qquad
 D=\diag(\log\NN\A)_{\A\in S}.
\]
Here $U$ is the inverse incidence matrix, distinct from the matrices
$U_{\A}$ in Section~\ref{sec:lattice}. Write $\Lambda_K(v^j)=\log\NN v$
for $j\ge1$, with value zero on other ideals and on nonintegral quotients.

\begin{prop}\label{incidence}
In the coordinates of Theorem~\ref{C},
\begin{equation}\label{divbasis}
 \mathcal W_S=Z\left(\bigoplus_{\A\in S}\A\right),\qquad
 [\oa^S:\mathcal W_S]=\prod_{\A\in S}\NN\A,\qquad
 (UDZ-D)_{\B,\A}=\Lambda_K(\B/\A).
\end{equation}
For $\B\ne\oa$, the ideal of differences $y_{\B}-y_{\oa}$ as
$y$ varies over $\mathcal W_S$ has log norm $\Lambda_K(\B)$.
\end{prop}
\begin{proof}
If $y=Zx$ with $x_{\A}\in\A$, the difference
$y_{\A v}-y_{\A}$ adds exactly the divisors of $\A v$ with
$v$-exponent $1+v(\A)$. Conversely, in the ideal M\"obius
inversion $x=Uy$ pair the two possible exponents $k,k-1$
for each $v^k\parallel\B$. Each paired difference belongs to
$v^k$ by the Witt congruences. Intersect over $v$ to obtain
$x_{\B}\in\B$. The index follows since $Z$ is unitriangular.

For a single prime $v$ put $D_v=\diag(v(\A))$. The identity
\[
 (UD_vZ-D_v)_{\B,\A}=\mathbf1_{\B=\A v^j\text{ for some }j\ge1}
\]
follows on multiplying on the left by $Z$, since there are
$v(\B)-v(\A)$ positive powers dividing an integral quotient $\B/\A$.
Weight by $\log\NN v$ and sum. Equivalently, use $DZ-ZD=Z(\Lambda_K(\B/\A))_{\B,\A}$,
which is just $\sum_{\D\mid\mathfrak c}\Lambda_K(\D)=\log\NN\mathfrak c$.
Finally the ideal of differences is $\sum_{\oa\ne\D\mid\B}\D$.
This is $v$ for a power of $v$ and $\oa$ otherwise.
\end{proof}
Thus the familiar divisor identity has a realization on the actual
coefficient lattice. For example, over $\ZZ$ the possible differences from the unit
coordinate form $2\ZZ$ at $8$ and $\ZZ$ at $6$, since $2$ and
$3$ already generate the unit ideal. The matrix uses positive log indices. In the volume convention
below an index instead decreases degree by its logarithm. The entries do not give the slopes of the entire lattice.

\subsection{The restrictions}\label{sec:restrictions}
From now on work in $\QQ(\sqrt2)$ and put $L=\log\varepsilon$ with
$\varepsilon=1+\sqrt2$. For $\B=(\gamma)$ write $b=\NN\B$ and
$u_{\B}=\log(|\sigma_1\gamma|/\sqrt b)\pmod L$, with
$\sigma_1(\sqrt2)>0$ and $\sigma_2$ the other embedding. The choice of generator does not matter.
Fix large real $X$ and take $S$ to consist of all ideals of norm at
most $3X/2$. In $\mathcal W_S$ set the coordinates of norm at most
$Y$ equal to zero, where $1\le Y\le X$. Retain only the coordinates
\[
             \mathcal B=\{\B:X<b\le 3X/2\}.
\]
Call the resulting image $E(Y)$. On each retained coordinate use
the metric
\begin{equation}\label{metric}
 \|z\|_{b,s}^2=\frac{e^{-2s}|\sigma_1z|^2+e^{2s}|\sigma_2z|^2}
                        {2\sqrt2\,b}.
\end{equation}
Different coordinates are orthogonal. We put this metric on the
image directly. Multiplication by $\varepsilon$ identifies the
metrics a period $L$ apart, preserving the vanishing of all the sums below.
At $b=1$ the lattice $\oa$ has covolume one.

Divide $(X,3X/2]$ into $m$ equal half-open intervals $J$, open on the left,
where $1\le m\le\sqrt X/48$. On each interval impose one equation in $\oa$,
\begin{equation}\label{sums}
 R(y)_J=\sum_{b\in J}y_{\B}=0,\qquad K_m(Y)=\ker(R|_{E(Y)}).
\end{equation}
Here and below the sum runs over ideals, with repeated norms retained.
The lattices are nested as $Y$ increases. On the infinite table the
shifts $y_{\A}\mapsto y_{\A\mathfrak c}$ preserve the congruences
since $v(\A\mathfrak c)\ge v(\A)$. We do not require the finite
intervals or their sum equations to be invariant under all shifts.

\begin{lemma}\label{rows}
Write $P^-(\B)=\min_{v\mid\B}\NN v$. Then
\[
 E(Y)=\bigoplus_{\B\in\mathcal B} I_{\B}(Y),\qquad
 \B\subseteq I_{\B}(Y),\qquad
 I_{\B}(Y)=\B\ \Longleftrightarrow\ P^-(\B)\ge b/Y.
\]
At $Y=1$, $I_{\B}(1)$ is $v$ for $\B=v^k$, $k\ge1$, and $\oa$
otherwise. At $Y=\sqrt X$ precisely the prime ideals have $I_{\B}(Y)=\B$.
The map $R$ is onto for every $Y$ and its kernel is saturated of
integer rank $2|\mathcal B|-2m$.
\end{lemma}
\begin{proof}
Project first to the union of the low labels and the retained ones,
using Theorem~\ref{C}. Two retained labels cannot differ by a prime
ideal power since their norm ratio is less than two. For
$v^k\parallel\B$, $q=\NN v$, take the least $1\le j\le k$ with
$b/q^j\le Y$. The required exponent of $v$ in $I_{\B}(Y)$ is
$k-j+1$, or zero if no such $j$ exists. This proves the description
including equality at the cutoff. For a composite ideal
$P^-(\B)\le\sqrt b<b/\sqrt X$. Finally each interval has width
$W=X/(2m)\ge24\sqrt X$ and contains two consecutive integer squares
$n^2,(n+1)^2$, by the spacing between squares. The corresponding
ideals contain $n$ and $n+1$ respectively, so their sum is $\oa$.
\end{proof}

\subsection{Where the angle enters}
For a Euclidean lattice $A$ let $\deg A=-\log\operatorname{covol} A$
in its real span, and let $D_+(A)$ be the maximum degree over all
sublattices, including the zero lattice of degree zero. A maximum
exists since at each positive rank the nonzero basis wedges belong to a discrete exterior lattice and saturation
can only increase degree. Define
\[
 \Delta_m(Y,s)=D_+(K_m(Y))-\deg K_m(Y),\qquad
 H(t)=\tfrac14\log2-\tfrac12\log\cosh(2\,{\rm dist}(t,L\ZZ)).
\]
In particular $H$ is nonnegative, periodic and Lipschitz.
An ordinary determinant on a fixed $K$-subspace is insensitive
to $s$ since the two real rescalings cancel. Integer lines in
that space can detect $s$.

\begin{prop}\label{compareall}
Put $B_J=\sum_{b\in J} b$ and
$\mathcal T_Y=\{\B\in\mathcal B:P^-(\B)\ge b/Y\}$. Then
\begin{align}
 \deg K_m(Y)&=\sum_{\B\in\mathcal B}\log\frac b{\NN I_{\B}(Y)}
                         -\sum_J\log B_J,\label{ordinary}\\
 0\le\Delta_m(Y,s)&-\sum_{\B\in\mathcal T_Y}H(u_{\B}-s)
                  \le\sum_J\log B_J\ll m\log X.\label{allcomp}
\end{align}
Relative to the kernel on $\oa^{\mathcal B}$, the integral index
is exactly $\prod_{\B\in\mathcal B}\NN I_{\B}(Y)$.
\end{prop}
\begin{proof}
For a lattice surjection with the orthogonal quotient metric, degree
is additive between kernel and image. This follows by projecting a
basis extending a kernel basis. For any sublattice the degree is at
most the sum of the kernel and image degrees, since projecting away
the full kernel can only shorten volumes. In particular $D_+$ is
subadditive for such sequences and additive on orthogonal sums,
where the opposite inequality follows by taking sums of maximizers.

In a row put $r=b/\NN I_{\B}(Y)$. Its degree is $\log r$.
The arithmetic-geometric mean bounds the degree of any line by
$\frac12\log r+\frac14\log2$, less than $\log r$ when $r\ge2$.
For $r=1$ only generators can have length at most one. A generator
shifted by a unit to minimize the distance to $s$ has squared length
$\cosh(2\,{\rm dist}(u_{\B}-s,L\ZZ))/\sqrt2$. Thus the excess
of $D_+$ over degree is exactly $H(u_{\B}-s)$ in this case.

With the target norm $\|\cdot\|_{1,s}$, the real map on an
interval has $RR^*=B_J I_2$. Hence the quotient metric divides
lengths by $\sqrt{B_J}$. Its target has both degree and maximum
degree $\log B_J$, by the same row calculation. Subadditivity and
$D_+(K_m(Y))\le D_+(E(Y))$ give \eqref{allcomp}. The number of
ideals of each norm is bounded by the ordinary divisor function,
so $\log B_J\ll\log X$. Surjectivity for both source lattices
gives the asserted index by taking quotients.
\end{proof}

For these fixed sum equations the error in \eqref{allcomp} is
nondecreasing in $Y$. Indeed write $E_i=E(Y_i)$, $K_i=K_m(Y_i)$
for $Y_1\le Y_2$. Let $M\subset K_1$ and $N\subset E_2$ maximize
degree in their respective lattices. The elementary volume inequality
\[
 \deg M+\deg N\le\deg(M+N)+\deg(M\cap N)
\]
follows by projecting away the common span, then comparing the
volume of the joined bases with the product of their volumes.
Indeed both lattices lie in $E_1$, so their real spans are rational there
and intersect in the real span of $M\cap N$.
To avoid any primitivity assumption, use bases of $M$ and $N$
adapted to the common real space. The lattices there have product
of covolumes equal to the product for their sum and intersection,
by the index formula. The two projected bases span independent
spaces, giving the inequality. As $M\cap N\subset K_2$,
\[
 D_+(E_2)-D_+(K_2)\le D_+(E_1)-D_+(K_1).
\]
The error is $\sum_J\log B_J$ minus this decreasing difference.
Its total variation over all cutoffs is therefore at most
$\sum_J\log B_J$.

\section{How much is lost by choosing the short lines?}\label{sec:gap}

Fix $Y=1$, and abbreviate $K_m(1)$ to $K_m$. Let $\mathcal P$
be the prime ideals in $\mathcal B$ and $\mathcal C$ the other
rows. The prime rows include inert primes. For $\B\in\mathcal C$
one has $\NN I_{\B}(1)\le\sqrt b$ by Lemma~\ref{rows}. In such
a row choose a generator $z$ balanced by a unit so that
$\|z\|_{b,s}^2\le \NN I_{\B}(1)/b$.
Then $z,\varepsilon z$ form a basis of lengths at most
$\varepsilon X^{-1/4}$. On a prime row the unit ball spans just
a shortest line of degree $H(u_v-s)$, except when
$u_v-s=L/2\bmod L$. At this tie the two generators of length one
form a basis. Indeed nongenerators have squared length at least
$\sqrt2$, and the generators are unit multiples of each other.

Let $L_m(s)$ be the intersection of $K_m$ with the real span
of all vectors of length at most one in $E(1)$. We take the span
before imposing the sums. Outside the finite set of ties this
keeps all composite rows and one line on each prime row.
Write
\[
 J_m(s)=\deg L_m(s)-\deg K_m,\qquad
 A_X(s)=\sum_{v\in\mathcal P} H(u_v-s).
\]
Up to Section~\ref{sec:more} we need only elementary counting and volumes.

\subsection{The size of each interval}
For each $J$ define
\[
 C_J=\sum_{\B\in\mathcal C,\ b\in J} b,\qquad
 x_v=\NN v/C_J\quad(\NN v\in J),\qquad
 \rho_J=\sum_{v\in\mathcal P,\ \NN v\in J}x_v.
\]
We claim that $C_J\asymp XW$, that the composite rows alone
map onto $\oa$ and that $\rho_J\ll1/\log X$.

For the upper count choose a generator of every ideal with first
embedding positive and logarithmic angle in $[0,L)$. This gives
a unique lattice point in one of two bounded sectors after scaling
by $\sqrt X$. The sectors for an interval of length $W$ have
total area $O(W)$ before scaling down and perimeter $O(\sqrt X)$.
Covering by translates of a fixed fundamental parallelogram gives
$O(W+\sqrt X)=O(W)$ points.

For the lower count subdivide $J$ into intervals of lengths between
$24\sqrt X$ and $48\sqrt X$. In each take the ideals
$(6)(a+j\sqrt2)$ for $1\le j\le\lfloor\sqrt X/24\rfloor$,
choosing $a>0$ so that $36(a^2-2j^2)$ is in that interval.
The allowable interval for $a$ has length at least
\[
 \frac{24}{72\sqrt{1/24+2/24^2}}>1.
\]
Also $a>2j$. The two embeddings are positive and their ratio lies
between $1$ and $\varepsilon^2$. A totally positive unit changes
the ratio by a power of $\varepsilon^4$, so these ideals are distinct.
Each is divisible by prime ideals above both 2 and 3. Its row is $\oa$
by Lemma~\ref{rows}. This proves the lower bound and surjectivity.

There are $O(W/\log W)$ rational primes in $J$. Here is an
elementary sieve proof. Set $z=W^{1/5}$,
$G_z=\sum_{r\le z}\mu^2(r)/\varphi(r)\gg\log z$,
$y_r=\mu(r)/(\varphi(r)G_z)$ and
$\lambda_d/d=\sum_{k\le z/d}\mu(k)y_{dk}$.
The lower bound follows by partial summation from the positive
lower density of squarefree integers, using $\sum_{j\ge2}j^{-2}<1$.
Then $\lambda_1=1$, $|\lambda_d|\le d$, and
\[
 \sum_{d,e\le z}\frac{\lambda_d\lambda_e}{[d,e]}
 =\sum_{r\le z}\varphi(r)
   \left(\sum_{r\mid d,\ d\le z}\lambda_d/d\right)^2=1/G_z
\]
by inversion over multiples. Sum $(\sum_{d\mid n,\ d\le z}\lambda_d)^2$
over $n\in J$. Each prime contributes one and the sum is
$W/G_z+O(z^4)$. Inert primes contribute at most $O(1+W/\sqrt X)$
additional ideal norms. This proves the claim. In particular,
$x_v\asymp 1/W$ uniformly.

\subsection{An explicit determinant}
Let $C_m$ denote the kernel on the composite rows alone. One full
$\oa$ row in each interval can absorb the sum of the others.
Away from ties,
\[
 \operatorname{rk} C_m=2|\mathcal C|-2m,\qquad
 \operatorname{rk} L_m(s)=2|\mathcal C|+|\mathcal P|-2m.
\]
At a tie add one to the second rank for each tied row. All ranks
here are over $\ZZ$. Subtracting the value of each other basis
vector on the absorbing row gives a basis of $C_m$ of lengths
at most $\sqrt{5/2}\,\varepsilon X^{-1/4}<1$ for large $X$.
Any lattice generated by vectors of length at most one has
$D_+=\deg$. Indeed each orthogonal quotient by a saturated sublattice
is generated by vectors of length at most one. Selecting an independent
set of full rank bounds its covolume by one.

For a prime row choose a unit vector $e_v$ along the short line in
orthonormal coordinates for the target metric at $b=1$. Put
\[
 B_{J,s}=\sum_{\NN v\in J}x_v e_v e_v^{\mathsf T},\qquad
 Q_X=\sum_J\log\frac{1+\rho_J}{1+\rho_J/2},
\]
where $v$ runs over prime ideals. Outside ties we have
\begin{align}
 J_m(s)&=A_X(s)+\sum_J\left(\log(1+\rho_J)
                -\tfrac12\log\det(I_2+B_{J,s})\right),\label{detread}\\
 0&\le J_m(s)-A_X(s)-Q_X
       \le\tfrac18\sum_J\rho_J^2\ll m/(\log X)^2.\label{detloss}
\end{align}
Indeed, modulo $C_m$ the prime rows are unrestricted. On each
interval the quotient norm squared of a tuple $(z_v)$ is
\begin{equation}\label{couple}
       \sum_{\NN v\in J}\|z_v\|_{\NN v,s}^2
                 + C_J^{-1}\left\|\sum_{\NN v\in J}z_v\right\|_{1,s}^2 .
\end{equation}
This follows by minimizing the real cost of the compensating
composite coordinates. The minimizer assigns to each such row
the fraction $b/C_J$ of the required sum. Surjectivity ensures
there is no extra integral index. Restriction to the lines gives
the same formula. The determinant multiplier on squared volumes
is $(1+\rho_J)^2$ for the full rows and $\det(I_2+B_{J,s})$
for the lines by $\det(I+T^*T)=\det(I+TT^*)$.
The latter determinant lies between $1+\rho_J$ and
$(1+\rho_J/2)^2$ by its trace and positivity. This gives
\eqref{detread} and \eqref{detloss} by $\log(1+t)\le t$.

\subsection{Optimizing over all sublattices}
The choice of shortest lines can be improved when two generators
have nearly equal lengths. We determine the average gain, including
its leading constant. Write $\langle f\rangle=L^{-1}\int_0^L f(s)\dd s$.

\begin{main}[Average cost of choosing shortest lines]\label{gain}
Uniformly for $1\le m\le\sqrt X/48$,
\begin{equation}\label{gainmean}
 \left\langle\Delta_m(1,\cdot)-J_m\right\rangle
 =\left(\frac{\sqrt2}{4L}+O(1/\log X)\right)
                  \sum_{v\in\mathcal P}x_v^2 .
\end{equation}
The integrand is nonnegative and its mean is $O(m^2/(X\log X))$.
For every shift, including ties, it is $O(m/\sqrt X)$.
\end{main}
\begin{proof}
All the functions being integrated are measurable. In particular
a maximum over integer sublattices is a supremum over a countable
set of continuous functions. We may ignore ties for this proof.
The degree of $C_m$ equals $D_+(C_m)$. Therefore $D_+(K_m)$ equals
$\deg C_m$ plus the maximum degree of the prime rows in the metric
\eqref{couple}. The upper bound follows from subadditivity and
the reverse bound by lifting a maximizing sublattice with the
whole kernel. We can work on one interval at a time.

Write $H_v=H(u_v-s)$ and set
\[
 a_v=\tfrac12\log(1+x_v),\qquad
 b_v=\tfrac12\log(1+x_v/(1+\rho_J)).
\]
Call a row near a tie if $H_v<a_v$, and write $T$ for these
rows in $J$. Let $S$ be the sum of the short lines outside $T$
inside the prime quotient. Each of their generators has length
$\exp(a_v-H_v)\le1$ in \eqref{couple}, so $D_+(S)=\deg S$.
The sum $S$ is saturated because each line is primitive.

Let $F$ be the sum of all the short lines with metric \eqref{couple}.
When adding the omitted lines successively to $S$, the determinant
formula in \eqref{detread} gives
\[
   \deg S-\deg F=\sum_{v\in T}(c_v-H_v),\qquad
   c_v=\tfrac12\log(1+x_v e_v^{\mathsf T}(I_2+B')^{-1}e_v),
\]
where $B'$ uses the lines already present. Thus $b_v\le c_v\le a_v$.

We bound the remaining gain in the quotient by $S$. Project first
onto each of the full rows in $T$, retaining its induced quotient
metric and passing to the kernel for the next row. For a prescribed
coordinate $z_v$, minimizing over all other real coordinates
in \eqref{couple} gives squared length
\[
       \left(1+\frac{x_v}{1+\rho_J-x_v}\right)\|z_v\|_{\NN v,s}^2.
\]
Indeed the other rows can absorb part of $z_v$ with total weight
$C_J+\sum_{w\ne v}\NN w$. Minimizing with any previous coordinates
fixed to zero can only cost more. Quotienting by $S$ does not alter
this lower bound since every element of $S$ vanishes on $T$.
Hence this row contributes at most $(H_v-b_v)_+$ to the maximum
degree, by the rank-one and rank-two volume bounds.
After these projections the remaining lattice is the quotient of
the other rows by their short lines. Dropping the nonnegative last
term of \eqref{couple} can only decrease quotient lengths.
The resulting orthogonal sum has one generator of length
$\exp(H_v)\ge1$ in each quotient row. Its maximum degree is zero.

It follows that the gain $g_J$ over $\deg F$ in this interval satisfies
\begin{equation}\label{ties}
 \left|g_J-\sum_{v\in T}(a_v-H_v)\right|
       \le\sum_{v\in T}(a_v-b_v)
       \le \tfrac12\rho_J\sum_{v\in T}x_v .
\end{equation}
For the lower bound take $S$ itself. For the upper bound add
$\sum_{v\in T}(H_v-b_v)_+$ to $\deg S$ and use $H_v<a_v$.
Nonnegativity follows by taking $F$.

At distance $t$ from a tie,
$H(L/2-t)=t/\sqrt2+O(t^2)$ since $\tanh L=1/\sqrt2$.
Thus the fraction of shifts with $v\in T$ is $O(x_v)$, and
\[
 \langle(a_v-H_v)_+\rangle
 =\frac{\sqrt2}{L}a_v^2+O(a_v^3)
 =\frac{\sqrt2}{4L}x_v^2+O(x_v^3).
\]
Integrate \eqref{ties} and sum over $J$. There are $O(X/\log X)$
prime rows and $x_v\asymp m/X$. This proves \eqref{gainmean}.

For a uniform bound choose just one line even at an exact tie.
The proof of \eqref{ties} applies to this choice. Restoring the
second generator adds a direction of projected length at most
$\sqrt{1+x_v}$, since that generator has length one before the
coupling. Thus the gain over the prescribed span in either convention
is $O(\sum_{v\in T}x_v)$ per interval. The condition $H_v<a_v$
confines the angle to distance $O(1/W)$ from the tie. In the two
sectors used above, intersect this angular interval with the norm
interval $J$. Splitting at the angle boundary if needed, the total
area is $O(1)$ and the perimeter is
$O(W/\sqrt X+\sqrt X/W)$. Covering by fundamental cells bounds the
number of these ideals by $O(W/\sqrt X)$ since $W\ge24\sqrt X$.
Each contributes $O(1/W)$. Summing proves the assertion.
\end{proof}

\begin{cor}\label{harmonic}
Put $\mathscr F(f)=-\langle f(s)\cos(2\pi s/L)\rangle$ and
$h_1=\langle H(s)\cos(2\pi s/L)\rangle$. Then $h_1>0$ and
\begin{equation}\label{fullharmonic}
 \mathscr F(\Delta_m(1,\cdot))=
 -h_1\sum_{X<\NN v\le3X/2}\Re\xi(v)+O(m/(\log X)^2).
\end{equation}
The same formula holds with $J_m$ in place of $\Delta_m(1,\cdot)$.
\end{cor}
\begin{proof}
On $[0,L/2]$ the function $H$ is strictly decreasing. Integration
by parts against the cosine gives $h_1>0$. By evenness and translation,
each prime contributes $-h_1\cos(2\pi u_v/L)=-h_1\Re\xi(v)$.
The constant $Q_X$ drops out in \eqref{detloss}. For the maximum,
the extra error is bounded by \eqref{gainmean}, since the gain is
nonnegative. The restriction on $m$ makes this smaller than the
displayed error.
\end{proof}

\subsection{More intervals and an explicit constant}\label{sec:more}
We can dispense with the sum over primes in Theorem~\ref{gain}
and impose more equations at the same time. This step uses two
classical counting estimates. Let $t_J$ be the midpoint of $J$.

\begin{cor}\label{many}
For sufficiently large $X$ and $1\le m\le X^{2/3}/\log X$ put
\[
   R_m=1+\frac1{12m}\sum_J(W/t_J)^2=1+O(m^{-2}).
\]
Uniformly in this range,
\begin{equation}\label{pure}
 \left\langle\Delta_m(1,\cdot)-J_m\right\rangle
 =\frac{\sqrt2}{L^3}\frac{m^2}{X\log X}
           \left(R_m+O(1/\log X)\right).
\end{equation}
The comparison \eqref{allcomp} for every $Y$, the mean formula
\eqref{gainmean} and the first harmonic formula \eqref{fullharmonic}
hold throughout this range. The pointwise gain is
$O(m(1/\sqrt X+\sqrt X/W^2))$.
\end{cor}
\begin{proof}
Landau's ideal count in degree two \cite[eq.~(2)]{LLM} gives
\[
     \#\{\A:\NN\A\le t\}=c t+O(t^{1/3}),\qquad c=L/\sqrt2.
\]
To identify $c$, use the two sectors above with $0<n\le t$.
Their total area is $2Lt$ by the Jacobian calculation in
Section~\ref{sec:range}, and the embedding lattice has
covolume $2\sqrt2$. The boundary costs $O(\sqrt t)$, which
suffices to identify the leading coefficient.

Now $W\ge X^{1/3}\log X/2$. For a prime $v$ of norm $q$, the
number of multiples in $J$ is $cW/q+O(X^{1/3})$ by counting
ideals in $J/q$. This estimate is uniform, with zero multiples if
$q>3X/2$. Since $q\ge2$, no prime divides every label in $J$.
The sum of the label ideals is therefore $\oa$. This proves
surjectivity for every $Y$ and gives \eqref{allcomp}.
For a full composite row at $Y=1$, take multiples of the ideal
$(\sqrt2)(3+\sqrt2)$ of norm $14$. Its two prime divisors
are distinct. The count is $cW/14+O(X^{1/3})$, positive for
all sufficiently large $X$ uniformly in the allowed intervals.

The interval sieve above still applies, since $\log W\asymp\log X$.
Partial summation of the ideal count, followed by deleting the prime
rows, gives
\[
 C_J=cWt_J+O(X^{4/3}+XW/\log X)=cWt_J(1+O(1/\log X)).
\]
Thus $\rho_J\ll1/\log X$ and $x_v\asymp 1/W$ as before.
These are the only size estimates needed for \eqref{gainmean}.
The perimeter argument for the pointwise bound now costs
$O(1+W/\sqrt X+\sqrt X/W)$ ideals per interval. Multiply by
$O(1/W)$ and use $2/W\le1/\sqrt X+\sqrt X/W^2$.
The mean error $O(m^2/(X\log X))$ is still $O(m/(\log X)^2)$,
so \eqref{fullharmonic} follows as well.

For $t\in J$ put $f(t)=(t/t_J)^2$. This bounded function has
total variation $O(1)$ on the entire band. Each interval and
each jump costs $O(W/X)$. The prime ideal theorem gives
$\pi_K(t)=\operatorname{Li}(t)+O(t/\log^2 t)$ here, also directly
from the prime number theorem modulo $8$ \cite{IK} by counting
the two primes over each split prime and $O(\sqrt t)$ inert primes.
Partial summation, including the jumps, gives
\[
 \sum_{v\in\mathcal P}f(\NN v)
  =\frac{1}{\log X}\int_X^{3X/2}f(t)\dd t+O(X/\log^2 X)
  =\frac{X R_m}{2\log X}+O(X/\log^2 X).
\]
The last equality integrates a quadratic about each midpoint.
Multiply by $(cW)^{-2}(1+O(1/\log X))$ to obtain $\sum_v x_v^2$.
Substitute in \eqref{gainmean} to get \eqref{pure}.
\end{proof}

In particular, as $m$ tends to infinity the leading constant in
\eqref{pure} is $\sqrt2/L^3$. For a single interval the correction
is visible even in the limit, since $R_1=76/75$.

\section{How far can the cutoff move?}\label{sec:range}
Let $\bar H=\langle H\rangle$ and $N_Y=|\mathcal T_Y|$.
As $Y$ decreases from $X$ to $\sqrt X$, the sum in \eqref{allcomp}
passes from all the ideals in the band to just the prime ideals.
Here we bound its deviation from the mean for an initial part of
this change. We keep the endpoints sharp and allow every shift $s$.

\begin{main}[A range of cutoffs]\label{D}
For every fixed $1/2\le\theta<1$, put $a=1/(1-\theta)$.
For any fixed $B\ge0$ and every $\delta>0$,
\begin{equation}\label{range}
 \big|\Delta_m(Y,s)-N_Y\bar H\big|\ll_{\theta,B,\delta} X^{\theta+\delta}
 \quad\text{if}\quad
 1\le X/Y\le (\log X)^a(\log\log X)^B.
\end{equation}
The estimate holds uniformly in $s$ and
$1\le m\le\min(X^\theta,X^{2/3}/\log X)$.
No assumption on zeros is needed.
\end{main}

For example, take $V=\log X\log\log X$. We get a square-root
bound up to $X^\delta$ for $Y\ge X/V^2$, and a bound of order
$X^{5/6+\delta}$ for $Y\ge X/V^6$. Both cutoffs are much larger
than $\sqrt X$ for large $X$.

\begin{proof}
For an ideal $\D$ of norm $d\le B_1$ and any
$X\le A_1<B_1\le3X/2$ we first show
\begin{equation}\label{sector}
 \left|\sum_{\substack{A_1<b\le B_1\\\D\mid\B}}
      \big(H(u_{\B}-s)-\bar H\big)\right|\ll\sqrt{X/d}.
\end{equation}
Write $\B=\D\mathfrak c$, so that $u_{\D}$ translates the angle.
Take the unique generator of $\mathfrak c$ used in the sector
count above. In each of the two signs the real coordinates are
\[
    (\sqrt n\,e^u,\ \pm\sqrt n\,e^{-u}),\qquad
    A_1/d<n\le B_1/d,\quad 0\le u<L .
\]
The absolute Jacobian is one, so the centered integral vanishes.
The boundary meets $O(1+\sqrt{X/d})$ cells of the embedding
lattice, by the area of a fixed-width neighborhood of the four
arcs. In each interior cell the weight varies by $O(\sqrt{d/X})$,
since $H$ is Lipschitz and the gradient of $u$ has this order.
There are $O(X/d)$ such cells. This proves \eqref{sector}
uniformly, including when one boundary passes through lattice points.

Use inclusion and exclusion on the primes $v\mid\B$ with
$\NN v<b/Y$. For a squarefree product $\D\ne\oa$ of these primes
the extra constraint is the single strict inequality
$b>Y\max_{v\mid\D}\NN v$. Thus \eqref{sector} applies to each
term, including the empty product with no extra restriction.
Put $z=3X/(2Y)$. By \eqref{allcomp} the error is at most a constant
times
\begin{equation}\label{sieved}
      m\log X+\sqrt X
      \sum_{\substack{d=\NN\D\le 3X/2\\\D\ {\rm squarefree}\\
                      v\mid\D\ \Rightarrow\ \NN v\le z}}
                       d^{-1/2}.
\end{equation}
The norm constraint in this sum matters. To see its effect take
$1/2\le\sigma<1$. Multiplying each summand by
$(3X/(2d))^{\sigma-1/2}\ge1$ gives the upper bound
\begin{equation}\label{rankin}
 m\log X+
      (3X/2)^\sigma\prod_{\NN v\le z}(1+(\NN v)^{-\sigma})
 \le m\log X+C_\sigma X^\sigma
    \exp\left(C_\sigma\frac{z^{1-\sigma}}{\log(2+z)}\right)
\end{equation}
for \eqref{sieved}. Here $m\log X\le X^\theta\log X$ and
Corollary~\ref{many} justifies using \eqref{allcomp} for the larger
values of $m$. The product estimate follows by taking logarithms
and partial summation using $\#\{v:\NN v\le t\}\ll t/\log(2+t)$.
This is Rankin's elementary weighting argument for products of
small primes. With $\sigma=1/2$ alone the product estimate suffices
for $X/Y\le(\log X)^2$. Instead take
$\sigma=\theta+\min(\delta/3,(1-\theta)/2)$.
Then $a(1-\sigma)<1$. Throughout \eqref{range},
$z^{1-\sigma}=o(\log X)$, so the exponential is at most
$X^{\delta/3}$ for sufficiently large $X$.
\end{proof}

The same proof allows $1\le X/Y\le V(X)$ whenever
$\limsup_{X\to\infty}\log V(X)/\log\log X\le a$.
For fixed $\sigma$ as above we can increase $a$ slightly
and still have $a(1-\sigma)<1$. The starting value of $X$
may now depend on $V$.

\subsection{The remaining comparison}
Fix $m=\lfloor\sqrt X/48\rfloor$ and $Y_0=X/(\log X\log\log X)^2$.
For $1/2\le\theta<1$ consider the one-sided inequality
\begin{equation}\label{bridge}
 \mathscr F\big(\Delta_m(\sqrt X,\cdot)-\Delta_m(Y_0,\cdot)\big)
                \le C_\delta X^{\theta+\delta}
\end{equation}
for every $\delta>0$ and all sufficiently large real $X$.
Here is why the direction of the inequality matters.

\begin{prop}\label{implication}
If \eqref{bridge} holds, $L_K(s,\xi)$ has no zero in $\Re s>\theta$.
\end{prop}
\begin{proof}
By Theorem~\ref{D} the second term on the left costs
$O_\delta(X^{1/2+\delta})$ since the mean disappears. At
$Y=\sqrt X$ apply \eqref{allcomp} and Lemma~\ref{rows}. The
coefficient of the prime sum is $-h_1<0$. Summing the resulting
lower bounds on successive intervals of ratio $3/2$ gives
\[
        S(t)=\sum_{\NN v\le t}\Re\xi(v)\ge -C_\delta' t^{\theta+\delta}.
\]
Partial summation with a growing weight would not preserve this
one-sided estimate. Instead, for $\Re z>1$ the Euler product gives
\[
 z\int_1^\infty S(t)t^{-z}\frac{\dd t}{t}
   =\log L_K(z,\xi)
       -\sum_v\sum_{j\ge2}\frac{\Re(\xi(v)^j)}{j(\NN v)^{jz}} .
\]
Indeed conjugation pairs the coefficients at each norm, and the
double sum is holomorphic on $\Re z>1/2$.
Choose $b=\theta+\delta<1$ and add $C t^b$ to $S(t)$ to make it
nonnegative. If the integral now has abscissa of convergence
$\sigma_c>b$, it has a singularity there by the logarithmic moment
argument of Section~\ref{sec:phase}. Exponentiating the identity
first on $\Re z>1$ and continuing shows there are no zeros to
the right of $\sigma_c$. At $\sigma_c$ a nonzero value of the
$L$-function would provide a local logarithm and continuation,
while a zero would force the real logarithm to tend to minus
infinity from the right. The latter contradicts nonnegativity
since the added transform $C/(z-b)$ is bounded there. There is
no pole for this character. Thus the original integral is
holomorphic on $\Re z>b$, and exponentiating again excludes
zeros there. Let $\delta$ decrease to zero.
\end{proof}

Inequality \eqref{bridge} is open at both $\theta=5/6$ and
$\theta=1/2$. The estimate for optimizing the short lines controls
the difference between two ways to measure the same prime sum.
It does not bound the sum itself. Likewise the monotonicity after
\eqref{allcomp} concerns the error at each fixed shift. Taking a
cosine coefficient subtracts two positive averages, so that
monotonicity alone does not give \eqref{bridge}.

\section{Paying for the sum equations only once}\label{sec:variation}

What if we impose many sums at once, and the sums no longer take
every integral value? The image can change at each cutoff. We show
that the total cost of these changes is still small.

For this section work over $\QQ(\sqrt2)$. Keep any fixed subset of
the rows in $\mathcal B$, with their ideals $I_{\B}(Y)$ and norms
\eqref{metric}. Write $E_Y$ for their direct sum. Let $R$ consist of
$r\le X$ fixed sums of subsets of these rows, possibly overlapping.
Put $K_Y=E_Y\cap\ker R$ and $\delta(A)=D_+(A)-\deg A$.
The real map $R$ and its kernel are fixed while $Y$ varies.

\begin{main}[Variation along a chain]\label{variation}
For every shift $s$ and $1\le Y\le X$,
\begin{equation}\label{varcost}
 \delta(K_Y)=
 \sum_{\substack{\B\ {\rm kept}\\ b/P^-(\B)\le Y}}H(u_{\B}-s)+e(Y,s),
 \qquad
 \sup_Y|e(Y,s)|+\operatorname{Var}_Y e(Y,s)\ll r\log(2X).
\end{equation}
Here variation means the supremum of the sum of absolute successive
changes over all increasing lists of cutoffs.
\end{main}
\begin{proof}
Consider the two costs
\[
 A(Y)=D_+(E_Y)-D_+(K_Y),\qquad B(Y)=\deg E_Y-\deg K_Y.
\]
The argument after \eqref{allcomp} gives $A(Y)\ge0$ and shows that
it decreases weakly with $Y$. It uses only the inclusion of the
ambient lattices and intersection with a fixed subspace.
The orthogonal projection of $E_Y$ away from the real kernel also
shrinks by inclusion, at constant rank. Its degree $B(Y)$ therefore
decreases weakly as well.

There are two bounds to check. First, in each ideal row a balanced
generator and its multiple by $\varepsilon$ have lengths at most
$\varepsilon$, by the proof of Proposition~\ref{compareall} and the
unit adjustment in Section~\ref{sec:gap}. Project these generators
and choose an independent subset spanning the quotient. Its rank
is at most $2r$, so $B(Y)\ge-2r\log\varepsilon$.

Second, give each target row the norm $\|\cdot\|_{1,s}$ divided
by $C X\sqrt{1+r}$. With $C$ large enough, $R$ is a contraction.
Indeed, the squared operator norm of each unscaled sum is at most
$\sum_{\mathcal B} b\ll X^2$. The scaled target $\oa^r$ has
maximum degree $O(r\log(2X))$ by the row calculation in
Proposition~\ref{compareall}. For a sublattice of $E_Y$, split off
its kernel under $R$ and apply the contraction to the quotient.
Its degree is at most the sum of the degrees of its kernel and its
actual image. Applying this to a maximizer and then to $E_Y$ bounds
both $A(Y)$ and $B(Y)$ from above. The argument never replaces the
image by all integral target vectors.

The row calculation gives the sum in \eqref{varcost} as $\delta(E_Y)$.
The error $B(Y)-A(Y)$ is a difference of two bounded monotone
functions. Their ranges bound its variation.
\end{proof}

In particular, even if we attach a different weight in $[-1,1]$ to
each jump and add them, the total error is $O(r\log(2X))$.
For $r\ll\sqrt X$ this costs only $O(\sqrt X\log X)$ over the
whole chain. The proof would not justify changing the equations
at each jump.

\paragraph{Sums coming from Frobenius.}
For example, for each $\D$ of norm at most $\sqrt X$, sum the
coordinates divisible by $\D$. This gives $O(\sqrt X)$ equations.
Each is the total sum after pulling back the high coordinates by
$(P_{\D} y)_{\A}=y_{\A\D}$ on the band scaled by $1/\NN\D$.
On the entire band these equations have full row rank over $K$
for large $X$. For each $\D$ choose a prime $v$ with
$X/\NN\D<\NN v\le 3X/(2\NN\D)$, possible uniformly by the
prime ideal theorem since $X/\NN\D\ge\sqrt X$.
The divisors of $\D v$ of norm at most $\sqrt X$ are exactly
the divisors of $\D$. These columns form a triangular matrix
with diagonal one in the ambient coordinates. This rank statement
does not imply integral surjectivity on $E_Y$.

\section{Two cutoffs and four degrees}\label{sec:four}

A product of two primes remembers the sum of their angles. The two
cutoffs below select exactly the products we need. We first isolate
one frequency. A change of metric then lets us test all positive
integer powers of $\xi$ together.

\subsection{Selecting the pairs}
Set $c=\sqrt{3/2}$ and $X=T^2$, for real $T$ sufficiently large.
On the high band set $P_v y=0$ for every $\NN v\le T$. Thus we
delete every row divisible by a small prime before applying
Theorem~\ref{variation}. Keep one sum over the remaining rows,
or use $1\le r\le T$ sums on fixed norm intervals. Write $K_Y$
for the resulting kernel and use $J_T$ for its change in maximum degree, distinct from the prescribed-line statistic in Section~\ref{sec:gap}. Put
\[
 J_T(s)=D_+(K_{cT},s)-D_+(K_T,s),\quad
 S_n(T)=\sum_{T<\NN v\le cT}\xi(v)^n .
\]
Conjugation makes each $S_n(T)$ real. Both cutoffs use the same equations. The ordinary degree of either
kernel is independent of $s$, as its real span is stable under the
two embeddings with equal dimensions.

A retained label has at most two prime factors with multiplicity,
since $T^3>c^2T^2$. A prime contributes at both levels. For $vw$
the cutoff is $\max(\NN v,\NN w)$. All pairs in $(T,cT]$ lie in
the high band after multiplication. Thus for some constant $C_T$
independent of $s$,
\begin{equation}\label{twolevels}
 J_T(s)=C_T+\sum_{\substack{\{v,w\}\\T<\min(\NN v,\NN w)\\\max(\NN v,\NN w)\le cT}}
                   H(u_v+u_w-s)+O(r\log(2T)).
\end{equation}
Here both norms must lie in the indicated interval and repeated
primes are allowed. The change in the error is covered by
\eqref{varcost}. For example, the first cosine gives
\begin{equation}\label{firstonly}
 \frac{\langle J_T(s)\cos(2\pi s/L)\rangle}{h_1}
 =\tfrac12\big(S_1(T)^2+S_2(T)\big)+O(r\log(2T)).
\end{equation}
An ordered square counts each unequal pair twice and each equal
pair once. This explains the plus sign in front of $S_2$.

\subsection{A fixed change of metric}
Put $s_*=L/2$, $\mathfrak l=(3+\sqrt2)$, $a=u_{\mathfrak l}\in(0,L)$.
In the integral basis $(1,\varepsilon)$ we have
\[
 \|x+y\varepsilon\|_{b,s_*}^2=(x^2+y^2)/b,\qquad
 M=\begin{pmatrix}2&1\\1&4\end{pmatrix},\qquad \det M=7 .
\]
Indeed multiplication by $3+\sqrt2$ has matrix $M$ and
$\|z\|_{b,s_*-a}^2=\|Mz\|_{b,s_*}^2/7$.
The matrix acts on every row and preserves the sum equations.
It maps $K_Y$ into itself with index $7^{\operatorname{rk}_{\oa}K_Y}$.
Rescaling by $1/\sqrt7$ restores the full volume, although it can
change volumes of sublattices. Set
\[
             G_7(T)=J_T(s_*-a)-J_T(s_*).
\]
For a character $\chi$ let $\beta(\chi)$ be the supremum of the real
parts of its nontrivial zeros, with no height restriction.

\begin{main}[Four degrees]\label{four}
Let $\beta_*=\sup_{n\ge1}\beta(\xi^n)$. Then
\begin{equation}\label{fourlimit}
 \limsup_{T\to\infty}
 \frac{\log(T+(G_7(T))_+)}{\log T}=2\beta_* .
\end{equation}
In particular the upper bound $G_7(T)\le C_\epsilon T^{1+\epsilon}$ for every $\epsilon>0$ is equivalent to the Riemann hypothesis
for all these powers. Replacing $1$ by $5/3$ tests whether every
power has no zero in $\Re z>5/6$. For $\xi$ alone the same two
tests apply to the left side of \eqref{firstonly}.
\end{main}

We give the analytic input once for this result and for the
generalization in Section~\ref{sec:ray}.

\begin{lemma}[Prime sums and zeros]\label{analytic}
Fix a number field and a finite modulus. Consider any family of
unitary Hecke characters with finite conductor dividing that modulus,
none a pure norm power. Omit primes dividing the modulus. Let
$Q_\chi$ equal three plus the sum of the absolute values of the archimedean
parameters, including integer angular frequencies. If
$\sup_\chi\beta(\chi)<b<1$, then, uniformly for $t\in\mathbb R$,
\begin{equation}\label{primebound}
 \left|\sum_{\NN v\le Z}\chi(v)(\NN v)^{-it}\right|
      \ll_b Z^b\log(Q_\chi+|t|)\qquad(Z\ge2).
\end{equation}
Conversely, for a fixed character a bound $O_\epsilon(T^{b+\epsilon})$
on the absolute value of its prime sum over $(T,cT]$, for every
$\epsilon>0$ and $1/2\le b<1$, implies $\beta(\chi)\le b$.
\end{lemma}
\begin{proof}
Use the classical continuation and functional equation for Hecke
functions \cite{Tate,IK}. In the strip $-3/2\le\Re z\le5/2$
their growth is polynomial in $Q_\chi+|\Im z|$, with fixed degree.
On the right edge use absolute convergence. On the left use the
functional equation for the primitive function. The absolute gamma
ratios reduce by recurrence to two linear factors per real place
and four per complex place. Finite conductors are bounded. The
strip bound follows by Phragm\'en--Lindel\"of after division by a
large fixed power of $Q_\chi+z$. Removing finitely many Euler
factors costs a bounded factor on this strip.

Choose $\sup\beta(\chi)<b_0<b_1<b$. On discs centered at $2+iu$
with left edge $b_0$, the Euler branch of $\log L$ exists, has
bounded central value and real part $O(\log(Q_\chi+|u|))$ from
above. Borel--Carath\'eodory followed by Cauchy's estimate gives
the same bound for $|L'/L|$ on $b_1\le\Re z\le2$. Use absolute
convergence farther right.

Apply truncated Perron inversion to $-L'/L(z+it)$ at
$W=\lfloor Z\rfloor+1/2$, on the line $1+1/\log W$ with height
$W^3$. Coefficients grouped by integer norm are $O_K(\log n)$.
The truncation error near $W$ is bounded by a constant times
$\log W\sum_{n\asymp W} W/(W^3|n-W|)$, and away from $W$ by
$O(W^{-2}\log^2 W)$ using absolute convergence. Move to $b_1$.
The horizontal integrals cost $O(W^{-2}\log(Q_\chi+|t|+W))$
and the vertical one costs
$O_b(W^{b_1}\log W\log(Q_\chi+|t|+W))$.
Prime powers of exponent at least two contribute
$O_K(\sqrt W\log^2 W)$. Remove the log weight by partial summation
and absorb powers of $\log W$ using $b-b_1$.

For the converse, sum over successive intervals of ratio $c$.
Partial summation now continues the prime series holomorphically
to $\Re z>b$. Add the absolutely convergent higher prime powers
in $\log L$ and exponentiate. Omitted Euler factors have no zeros
or poles in that half-plane.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{four}]
Write $h_n=\langle H(s)\cos(2\pi ns/L)\rangle$ and
$\nu_n=2\pi n/L$. Two integrations by parts, keeping the endpoint
derivatives, give for $n\ne0$
\[
 \nu_n^2h_n=\frac2L\left(\int_{-L/2}^{L/2}
       \operatorname{sech}^2(2s)\cos(\nu_n s)\dd s
                    -(-1)^n\tanh L\right).
\]
The integral has absolute value strictly smaller than $\tanh L$,
so $(-1)^nh_n<0$ and $h_n=O(n^{-2})$.
Expand \eqref{twolevels} using the absolutely convergent Fourier
series. The two frequencies $\pm n$ together contribute
$h_n\cos(\nu_n s)(S_n^2+S_{2n})$. Consequently
\begin{equation}\label{energy}
 G_7(T)=\sum_{n\ge1}|h_n|(1-\cos(\nu_n a))\,S_n(T)^2
                   +O(T/\log T+r\log(2T)).
\end{equation}
The diagonal cost uses the elementary prime count. Each coefficient
of a square is strictly positive. Otherwise $na\in L\ZZ$ and a
unit multiple of $(3+\sqrt2)^n$ would have conjugates of equal
absolute value. Its ideal would be invariant under conjugation,
contrary to $\mathfrak l\ne\overline{\mathfrak l}$.

When $\beta_*<1$, Lemma~\ref{analytic} and
$\sum |h_n|\log^2(3+n)<\infty$ give the upper bound in
\eqref{fourlimit}. When $\beta_*=1$ count primes trivially.
Conversely an exponent $2b<2$ on the left bounds the absolute
value of each fixed $S_n$ by $O_{n,\epsilon}(T^{b+\epsilon})$
by positivity. Apply the converse in Lemma~\ref{analytic} to
each power. The same argument for \eqref{firstonly} uses just
$|S_2|\ll T/\log T$. The term $T$ added in \eqref{fourlimit}
reflects the error allowance, with $\beta(\xi^n)\ge1/2$ by
the functional equation.
\end{proof}

\subsection{What the comparison still costs}
There is a direct way to see the angular question in \eqref{energy}.
Let $N(s)$ count prime angles in the band lying in the circular
arc $[s,s+a)$, and let $N$ count all primes in the band. Write $E$
for the nonnegative series in \eqref{energy}. Parseval gives
\[
 V=\langle |N(s)-aN/L|^2\rangle
 =\sum_{n\ge1}\frac{1-\cos(\nu_n a)}{\pi^2 n^2}S_n(T)^2,
 \qquad
 \tfrac14 L^2 V\le E\le (L\tanh L-\tfrac14 L^2)V .
\]
Indeed the squared modulus of the $n$th arc coefficient is
$(1-\cos(\nu_n a))/(2\pi^2 n^2)$. In the integral for $h_n$ we
may subtract $1/2$ from $\operatorname{sech}^2(2s)$, leaving a
nonnegative function of mass $\tanh L-L/2$. This gives both constants.

The tail above $M_0\ge1$ satisfies
\begin{equation}\label{tail}
 \sum_{n>M_0}|h_n|(1-\cos(\nu_n a))S_n^2
 \ll \frac{T}{M_0\log T}+\frac{T^2}{M_0^2\log T}.
\end{equation}
To see this, choose generators $\alpha,\gamma$ of two different
split primes so that the difference $t$ of their angles has
$|t|\le L/2$. For their norms $q,r$,
\[
 2\sqrt{qr}\,|\sinh t|=
 \big||\alpha\gamma'|-|\alpha'\gamma|\big|.
\]
The right side is an absolute trace or an absolute difference of
conjugates of an algebraic integer. It cannot vanish, since the
quotient of two distinct split prime ideals is not invariant under
conjugation. It is thus at least $2$, giving separation $\gg 1/T$.
In particular the conjugate pair over one rational prime is covered.

Write $S_n^{\rm sp}$ for the split part. For integer $B\ge1$ sum
$|S_n^{\rm sp}|^2$ with weights $(1-|n|/(2B))_+$ over all
integers $n$. The kernel is
$(2B)^{-1}|\sum_{j=0}^{2B-1}e^{2\pi i j u}|^2$
at normalized angular difference $u$. Its bound
$O(\min(B,1/(B\,{\rm dist}(u,\ZZ)^2)))$ and separation give
a sum $O(B+T)$ per point by splitting at distance $1/B$.
Since the weights are at least $1/2$ for $1\le n\le B$,
the resulting bound is $O((B+T)T/\log T)$.
Inert primes can share one angle. Their number is
$O(\sqrt T/\log T)$, which gives the same bound after squaring
and summing over $n$. Dyadic summation proves \eqref{tail}.
At $M_0=\sqrt T$ this is $O(T/\log T)$. The first square is
still among the terms to be estimated.

\paragraph{Why the sign matters.}
Write $D=D_+(\,\cdot\,,s_*)$ and, locally, $K=K_Y$. Define
\[
 \begin{aligned}
 U(K)&=D(K/\sqrt7)+D(\sqrt7 K)-2D(K),\\
 W(K)&=D(K/\sqrt7)+D(\sqrt7 K)-2D(MK/\sqrt7).
 \end{aligned}
\]
Both quantities are nonnegative. The first assertion follows from
convexity of $D(e^tK)$ as a supremum of affine functions.
For the second, multiplication by $3-\sqrt2$ has matrix $M'=7M^{-1}$.
Since the two ideals over $7$ are coprime, $MK+M'K=K$ and
$MK\cap M'K=7K$. Conjugating the labels and sending each entry $z$
to $\varepsilon\bar z$ interchanges the two images isometrically
in the chosen basis. The equations here are by norm and respect
this permutation. Apply the volume inequality after \eqref{allcomp}
to maximizers in $MK/\sqrt7$ and $M'K/\sqrt7$.

Denote the value at $cT$ minus that at $T$ by brackets. Then
$2G_7(T)=[U]-[W]$. The critical-line test needs
\[
                 [W]\ge[U]-O_\epsilon(T^{1+\epsilon}).
\]
Formula \eqref{energy} gives the opposite comparison within its
error. Separate nonnegativity does not control the difference
of the increments.

\section{A pair of ideal labels over any number field}\label{sec:ray}

Over $\QQ(\sqrt2)$ conjugation made the prime sums real. In a
general field a complex square can have either sign in its real
part. We use two ordered labels to obtain an absolute square.
The only extra integer in each pair is shared by its two entries.

\subsection{Which characters occur?}
Fix a number field $K$ of degree $d$ and a nonzero integral ideal
$\f$. Use only ideals prime to $\f$. At infinity keep positive real
coordinates and arbitrary nonzero complex coordinates, one per
conjugate pair. Call this group $K_{\infty,+}^\times$ and put
\[
 |Ny|=\prod_\tau |y_\tau|^{d_\tau},\qquad
 \|y\|^2=d^{-1}\sum_\tau d_\tau|y_\tau|^2,\qquad
 d_\tau=1\ \text{or}\ 2
\]
at real or complex places respectively. Form the group
\[
 G=\frac{\{(\A,y):\NN\A\,|Ny|=1,\ y\in K_{\infty,+}^\times\}}
          {\{((\alpha),\alpha^{-1}):\alpha\gg0,\
                         \alpha\equiv1\bmod\f\}},
\]
where $\A$ may be fractional. Congruences are local at primes of
$\f$ and $\alpha\gg0$ means totally positive. This is a finite
union of tori. Indeed there are finitely many narrow ray classes.
In each class the logarithms of absolute values, with their one
linear relation, are taken modulo the full lattice of logarithms of
positive ray units by Dirichlet's unit theorem. Complex phases are
already compact. Use Haar probability measure. Here $\widehat G$ denotes the group of continuous characters of $G$.

Put $\gamma_{\B}=[\B,b^{-1/d}\mathbf1]$.
For $\eta\in\widehat G$ set $\chi_\eta(\B)=\eta(\gamma_{\B})$.
These are the unitary Hecke characters of finite conductor dividing
$\f$, normalized by removing a common imaginary power of the norm
\cite{MP,Tate}. Indeed their rule on ray generators is given by
$\Phi(y)=\eta([\oa,|Ny|^{-1/d}y])$. Conversely a normalized pair
$\chi,\Phi$ gives $\eta([\A,y])=\chi(\A)\Phi(y)$ by the rule
$\chi((\alpha))=\Phi(\alpha)$. A pure norm power here must be
trivial. On positive integers congruent to one modulo $\f$ its
value is one, and consecutive terms of that progression have ratio
tending to one. This forces its exponent to vanish. Weak approximation
with the finite congruence then forces $\Phi=1$.
Define
\[
 \beta_{K,\f}=\sup\big(\{1/2\}\cup
           \{\beta(\chi_\eta):\eta\in\widehat G,\ \eta\ne1\}\big).
\]

\subsection{A shared integer selects the rows}
Keep $X=T^2$ and $c=\sqrt{3/2}$. Begin with ordered pairs
$(\B_1,\B_2)$ of total norm $X<b=b_1 b_2\le c^2 X$.
Delete a pair if either entry is the unit ideal or has a prime
factor of norm at most $T$. What remains must be two primes, since
three factors would give $b>T^3$. We do not restrict their individual
upper endpoints yet.

Apply Lemma~\ref{rows}'s divisibility rule separately in coordinate
$i$, with lower cutoff $Y/b_{3-i}$ and high band scaled by
$1/b_{3-i}$. The rule works over any field by Theorem~\ref{C}.
Explicitly, for $v^k\parallel\B_i$ let
\[
 v(I_i)=\#\{1\le j\le k:b/(\NN v)^j\le Y\},\qquad
 J_i=\B_i I_i^{-1}.
\]
There are no other prime factors of $I_i$. In particular $J_i$ is
integral. Taking the $\oa$-linear maps from $I_i$ to $\B_i^2$
gives the ideal $\B_iJ_i$ and reverses inclusion.
For $g_i=[\A_i,y_i]\in G$, choose $1/2<\lambda<1$ and a large
real scale $R$. Give this row the lattice and norm
\begin{equation}\label{rayrow}
 \begin{aligned}
 x_i&\in\A_i\B_i J_i,\quad n\in\ZZ,\quad
      x_1\equiv x_2\equiv n\pmod{\f},\\
 \|(x_1,x_2,n)\|_R^2
   &=R^2\sum_{i=1}^2\|b_i^{-1/d}y_i x_i-n\mathbf1\|^2+\lambda^2n^2 .
 \end{aligned}
\end{equation}
Changing representatives multiplies $x_i$ by the same ray generator
as $\A_i$, giving an isometry. Write $\ell=-\log\lambda$.
Let $F_R(g_1,g_2)$ be $D_+/\ell$ of the basic row obtained by
setting both $\B_i$ and both $J_i$ equal to $\oa$ in
\eqref{rayrow}, without a band condition.

\begin{lemma}\label{select}
For all sufficiently large $R$ the maximum degree of each actual
row divided by $\ell$ is
\[
 \mathbf1_{J_1=J_2=\oa}\,
            F_R(g_1\gamma_{\B_1},g_2\gamma_{\B_2}).
\]
The continuous function $F_R$ takes values in $[0,1]$, equals one
at the identity pair and has support shrinking to this pair as
$R\to\infty$.
\end{lemma}
\begin{proof}
For nonzero $x_i$ the product of absolute embedding values of
$b_i^{-1/d}y_i x_i$, with their multiplicities, is at least
$\NN J_i$. Thus vectors with $n=0$ have length at least $R$
unless zero. In any rank $j$ in this hyperplane, packing balls of
radius $R/2$ gives covolume at least $c_j R^j$ for a fixed $c_j>0$.
For a sublattice with nonzero projection to $n$, the volume of its
kernel is multiplied by at least $\lambda$. Hence at large $R$
only rank one can gain positive degree. A short generator must
have $n=\pm1$. Choose the positive sign. Two such vectors of
length at most one would differ by a vector of length at most two
with $n=0$, so there is at most one.

For a short vector the two normalized entries lie within $1/R$
of $\mathbf1$. Their absolute norms are less than two and nonzero
for large $R$. Hence both $J_i$ are trivial. The row now agrees
with the translated basic row. In the basic row each $x_i$
generates $\A_i$, is positive at real places and is one modulo $\f$.
Changing representatives puts both ideal components at $\oa$ and
both archimedean components close to $\mathbf1$. This proves the
support assertion. The vector $(1,1,1)$ realizes equality at the
identity. Locally the lattice has a fixed integral basis and only
finitely many possible short vectors, giving continuity.
\end{proof}

\subsection{The two measurements}
In the orthogonal sum of the retained rows require the sums of
$x_1,x_2,n$ to vanish separately. These are one vector equation.
Write $K_R(Y;g_1,g_2)$ for its kernel. Average along a common
translation, setting
\[
 f_R(h)=\int_G F_R(gh,g)\dd g,\qquad
 d_{R,Y}(h)=\ell^{-1}\int_G D_+(K_R(Y;gh,g))\dd g .
\]
We use $D_+$ directly. We will verify below that replacing it by
$\delta$ gives the same estimate. Write $\bar f_R=\int_G f_R$ and set
\begin{equation}\label{testR}
 B_R(T)=\int_G(f_R(h)-\bar f_R)
           \big(d_{R,cT}(h)-d_{R,T}(h)\big)\dd h .
\end{equation}

\begin{prop}\label{pairformula}
Uniformly for $R$ sufficiently large,
\begin{equation}\label{ordered}
 B_R(T)=\sum_{\eta\ne1}|\widehat f_R(\eta)|^2
   \left|\sum_{T<\NN v\le cT,\ v\nmid\f}\chi_\eta(v)\right|^2
     +O_{K,\f,\lambda}(\log(2RT)).
\end{equation}
\end{prop}
\begin{proof}
First bound the cost of the sum equation. Choose finitely many ideal
representatives and bounded archimedean representatives with
bounded inverses, using compactness. In \eqref{rayrow}, the norm
bounds $|n|$ and then each $\|x_i\|$ by a fixed power of $T$
times the row length. There are at most polynomially many rows
by ideal counting. Thus on the fixed target
$\A_1\oplus\A_2\oplus\ZZ$ we may divide lengths by $C T^C$
to make the sum a contraction. Its maximum degree is $O(\log(2T))$
by fixed rank and discreteness of each exterior lattice before
scaling. The proof of Theorem~\ref{variation} bounds the loss
of maximum degree by the same amount.

For the alternative with $\delta$, each row has covolume
$C_K^2 R^{2d}\lambda(\NN\f)^2\NN J_1\NN J_2$, independent of
$g_1,g_2$, where $C_K$ is the covolume of $\oa$ in our metric.
Indeed the coordinate change is triangular, and the two congruences
have combined index $(\NN\f)^2$ by coprimality. Before changing
metric, each row has index at most $(\NN\f)^2 b^2$ in the fixed
target lattice. Multiplying a fixed basis by that index supplies
independent row vectors of length at most $R T^{O(1)}$ up to a
fixed factor. Projecting to the quotient bounds its degree from
below by $-O(\log(2RT))$, and the contraction gives the upper
bound. The ordinary degree of the full sum disappears on centering.

At $Y=T$ neither entry passes the test in Lemma~\ref{select}, since each complementary norm exceeds $T$.
At $Y=cT$ both pass precisely when both primes are in $(T,cT]$.
Every such ordered pair lies in the band. After averaging over $g$
its contribution is $f_R(h\gamma_v\gamma_w^{-1})$ by translation
invariance. Integrating against $f_R-\bar f_R$ and applying Parseval
gives \eqref{ordered}. Indeed a character of the ratio contributes
$\chi_\eta(v)\overline{\chi_\eta(w)}$ up to conjugation, and summing
over the ordered pairs gives the absolute square. The diagonal
is present in full. Absolute summability of the weights follows
from $\|f_R\|_2\le1$.
\end{proof}

\subsection{Which scales see every character?}

One can average several scales to guarantee that every weight is
positive. In fact a single fixed scale almost always suffices.

\begin{main}[Two levels over a ray class group]\label{ray}
For each fixed $K,\f,\lambda$ and all sufficiently large $R$
outside a countable set,
\begin{equation}\label{raylimit}
 \limsup_{T\to\infty}
 \frac{\log\big(T+(B_R(T))_+\big)}{\log T}=2\beta_{K,\f}.
\end{equation}
For a choice without exceptional scales take any sufficiently large
$R_0$, put $R_k=2^kR_0$ and use
\[
 B(T)=\sum_{k=0}^{\lceil 6\log_2 T\rceil}2^{-k-1}B_{R_k}(T)
\]
in place of $B_R(T)$. The same equality holds.
\end{main}
\begin{proof}
We first control the growth of the frequencies. Let $\nu_\eta$
be the frequency vector of $\eta$ on the identity torus in fixed
linear coordinates. The archimedean size $Q_{\chi_\eta}$ of
Lemma~\ref{analytic} is $O_{K,\f}(3+\|\nu_\eta\|)$, since the
differential records the logarithmic frequencies modulo the common
norm and the integer angular frequencies. Real signs give only
finitely many possibilities.

In local coordinates at the identity of $G^2$ write representatives
as $(\oa,\exp z_i)$, with $z_i$ in the real Lie algebra of $G$.
Such coordinates exist since the ray units are discrete. For large
$R$ every short vector with $n=1$ in this neighborhood has $x_i=1$,
by discreteness of $\oa$ and proximity to $\mathbf1$.
By Lemma~\ref{select} the support is inside the chart. There
\begin{equation}\label{chart}
 F_R=\frac{[-\log(\lambda^2+R^2 P(z))]_+}{2\ell},
 \qquad P(z)=\sum_{i=1}^2\|\exp z_i-\mathbf1\|^2 .
\end{equation}
The quadratic term of $P$ is positive definite. On the support,
$|z|\ll 1/R$ and $|\nabla P|\ll1/R$. Thus $F_R$, extended by
zero, and its average $f_R$ are Lipschitz along each torus with
constant $O(R)$. Applying Parseval to difference quotients and
then Fatou's lemma yields
$\sum_\eta\|\nu_\eta\|^2|\widehat f_R(\eta)|^2\ll R^2$.
Consequently
\begin{equation}\label{logmoment}
 \sum_\eta \log^2 Q_{\chi_\eta}\,|\widehat f_R(\eta)|^2
          \ll\log^2(2R),
\end{equation}
using $\log(3+u)\le\log(3+R)+u/R$ and $\|f_R\|_2\le1$.
For a finite group this is immediate.

For any fixed $\eta$, the integral
\[
 \widehat f_R(\eta)=\int_{G^2}F_R(g_1,g_2)
          \overline{\eta(g_1/g_2)}\dd g_1\dd g_2
\]
has positive real part for sufficiently large $R$ depending on
$\eta$. Its mass is positive and its support shrinks to the identity.
This already suffices for the average over $k$. In \eqref{ordered}
the weighted sum of errors is $O(\log(2T))$. Completing the weights
of the main term to all $k\ge0$ costs $O(T^{-4})$ by Parseval and
the trivial prime count. The resulting weights are strictly positive
and have finite logarithmic second moment by \eqref{logmoment}.

For the single-scale statement it remains to exchange the order
of the quantifiers. For a finite group the support eventually
consists of the identity alone. Otherwise, set $p=\dim G^2>0$
and write $z=t\omega$ in polar coordinates. Near $t=0$,
\[
 P(t\omega)=t^2 A(t,\omega),\qquad A(0,\omega)>0 .
\]
The real analytic map $t\mapsto u=t\sqrt{A(t,\omega)}$ has
a real analytic inverse $t=t(u,\omega)$ near zero, with a
common neighborhood by compactness of the sphere. With $v=Ru$,
the integration range becomes $0\le v\le\sqrt{1-\lambda^2}$.
The logarithmic factor in \eqref{chart} now depends only on $v$.
Apart from a Haar normalization, the remaining factors are
\[
 \overline{\eta(\exp(z_1-z_2))}\,
   t(v/R,\omega)^{p-1}\,\partial_u t(v/R,\omega)/R ,
\]
where $z=t(v/R,\omega)\omega$. These are real analytic in $1/R$
with locally uniformly convergent series on the compact integration
domain. Indeed the inverse is jointly analytic in local sphere
charts, and the character in these coordinates is an exponential
of a linear form. A finite cover justifies termwise integration.
The common interval of analyticity is independent of the character.
The integral is not identically zero by the support argument. Its
zeros are isolated on this interval. A countable union over the
discrete, countable dual gives the stated exception.

Finally apply Lemma~\ref{analytic} in \eqref{ordered}, as in
Theorem~\ref{four}. The logarithmic moment gives the upper bound
when $\beta_{K,\f}<1$, and a trivial count suffices otherwise.
Each fixed nontrivial character has positive weight, giving the
converse for that character. The added term $T$ covers a trivial dual.
\end{proof}

One may also smooth the first factor in \eqref{testR} by the heat
kernel on the identity torus. The coefficient for each $\eta$ is
then multiplied by $e^{-\|\nu_\eta\|^2}$, using the corresponding
choice of heat time. It stays positive wherever it was positive.
The proof above shows why this extra smoothing is optional.

\paragraph{Scope of the criterion.}
Fix $1/2\le b<1$. The one-sided bound
$B(T)\le C_{K,\f,\epsilon} T^{2b+\epsilon}$ for every $\epsilon>0$
and all sufficiently large $T$, for \emph{every} number field
and modulus, is equivalent to absence of zeros in $\Re z>b$ for
all unitary Hecke characters other than pure norm powers. Norm
twists shift heights. To include pure norm powers one must also
supply the same zero bound for Dedekind zeta functions.

With this last input the conclusion extends to every continuous
finite-dimensional unitary Weil representation. Here is the
induction step \cite[Prop.~2.3.1 and \S3]{TateW}, also used
in \cite{Liu}. In the Grothendieck group express the representation
as an integral combination of induced characters over finite
extensions. The inducing characters can be taken unitary by
retaining only terms with real norm exponent zero, as explained
below. Induction preserves the finite $L$-factors. A product with
negative exponents can only acquire zeros in this region at poles
of inducing factors. At $1+it$ the net pole order is
$\dim\operatorname{Hom}_{W_K}(\mathcal N_K^{it},V)$
by Frobenius reciprocity, where $\mathcal N_K^{it}$ corresponds to
the ideal character $(\NN\cdot)^{it}$. This is nonnegative.
No bound for a single field or modulus supplies these hypotheses.

To see the normalization, the absolute value of a quasicharacter
is a real power of the norm since the norm-one class group is compact.
That power extends from the subgroup to the ambient Weil group.
Its induction is therefore a real norm twist of a unitary induction.
In an identity of virtual representations, constituents belonging
to different real exponents cannot coincide. Indeed the absolute
determinant of an irreducible constituent at a fixed element of
nonunit norm determines the exponent after division by dimension.
Keep only exponent zero on both sides.

The outstanding estimate already appears in \eqref{firstonly}.
The two cutoffs identify the desired square and the sum equations
have a controlled cost. Bounding that square for every large $T$
still requires cancellation between different primes.

\section{What balancing the lattice controls}\label{sec:balanced}

We return to Theorem~\ref{C}. Can control of every sublattice
supply the missing estimate in Theorem~\ref{four}? There are two
costs. One is the spread of the slopes after centering a lattice.
The other is the change in its center as we move the cut.
We bound the first and calculate the second in a family of examples.

\subsection{Two intervals of norms}
Work over $K=\QQ(\sqrt2)$ with the coefficient basis
$(1,1+\sqrt2)$ orthonormal in each copy of $\oa$. Write
$L=\log(1+\sqrt2)$, $z((\alpha))=\log|\alpha/\bar\alpha|/(2L)$
modulo one and $\xi=e^{2\pi i z}$. Fix $0<h<\log(4/3)$ and large $X$.
Take the split prime ideals $v$ with $|\log p-\log X|<h$,
where $p=\NN v$. Keep both conjugates. Put
\[
 w_v=\log p,\quad \ell_v=h-|\log p-\log X|,\quad W=\sum_v w_v\ell_v.
\]
We give a finite set $S$ of integral ideals on which multiplication
by each $v$ pairs some labels in the lower interval with labels
in the upper one. For integers $D>M>0$, $H>0$ set
\[
 \mathfrak l=(3+\sqrt2),\quad
 B=(7)^H(17)^H(23)^R\prod_v v^{2D-1},\qquad
 A=B(\mathfrak l/\bar{\mathfrak l})^a(17)^j(23)^m\prod_v v^{k_v}.
\]
Use $|k_v|\le M$, $|a|,|j|\le H$ and all integers $m$ placing
$x_A=\log(\NN A/\NN B)$ in one of the two open intervals of length
$h$ centered at $\pm(\log X)/2$. Take $R$ large enough to clear
negative powers. Put $\theta_A=z(A/B)$.

Only the pairs $e=(A,Av)$ differ by powers of a single prime
ideal. Indeed a change in $a,j$ or $m$ changes at least two
valuations, and two steps at $v$ exceed the available range.
For any one $v$ the edges form a matching. By Theorem~\ref{C}
each edge imposes equality modulo $v^{2D+k_v(A)}$. Replace all
these depths by $2D$, writing $\Lambda$ for the resulting lattice.
The log covolume changes by at most $M\sum_e w_e$, even after
intersection with any fixed rational subspace. Change one depth at
a time and bound the index by the index before intersection.
Here $w_e=w_v$. We always let $D,H,M$ tend to infinity in that
order before increasing $X$. Thus the replacement is harmless for
costs divided by $D$.

With $Z=(2M+1)^{\#\{v\}}(2H+1)^2/(2\log23)$, the counting measure
divided by $Z$ tends on each interval to $\dd x\,\dd\theta$.
For fixed exponents $k_v$, the variable $j$ supplies uniform
residues modulo $2\log23$ because $\log17/\log23$ is irrational.
Independently $a$ supplies uniform angles since $2z(\mathfrak l)$
is irrational. A rational value would give a power of
$\mathfrak l/\bar{\mathfrak l}$ equal to the unit ideal.
These two applications of equidistribution also show that the
lower ends of $v$-edges have uniform angles and total mass
$\ell_v$ in the limit. The excluded face $k_v=M$ costs a
fraction $1/(2M+1)$ before the norm restriction.

\subsection{An estimate for all integer sublattices}
For $U\subset S$ take $\Lambda\cap K^U$, setting all other
entries to zero. At an edge inside $U$ divide both coordinates
by a generator of $v^D$. At an edge leaving $U$ divide the one
remaining coordinate by a generator of $v^{2D}$. Multiply the
divisors at each vertex. The resulting lattice $\mathcal M$
has degree zero since each incident edge originally cost
$2Dw_e$. Here degree is minus log covolume, with no division by
the field degree. Locally at an internal edge, up to coordinate
units, the two directions are
\[
 \pi_v^{-D}\oa_v(1,1)+\pi_v^D\oa_v(1,-1)
\]
for a uniformizer $\pi_v$. At a cut edge the surviving coordinate
is now standard.

\begin{main}[Spread after balancing]\label{spread}
For integer rank $n=2|U|>0$ define $\lambda_i$ by
\[
 \max_{A\subseteq\mathcal M}(\deg A-t\,\mathrm{rank}\,A)
       =\sum_{i=1}^n(\lambda_i-t)_+.
\]
Here $A$ runs over all integer sublattices including zero.
With $r_p=2D\log p$ and each rational prime counted once,
\[
 \frac1n\sum_i\lambda_i^2\le\frac12\sum_p r_p^2,\qquad
 \log\left(\frac1n\sum_i e^{a\lambda_i}\right)
       \le\frac12\sum_p(\cosh(ar_p)-1)\quad(a\in\mathbb R).
\]
In particular $\max_A\deg A\le n(\sum_p r_p^2)^{1/2}/(2\sqrt2)$.
\end{main}
\begin{proof}
Independently choose signs $\eta_p$ and multiply vertex $A$ by
$\prod_v\eta_{\NN v}^{k_v(A)}$. This is an isometry. It interchanges
the two local directions exactly at primes of negative sign.
Using the same sign on both branches matters because a rational
subspace can couple them.

Write $F_\eta(Y)$ for the degree of the intersection of the new
lattice with a rational subspace $Y$. It equals the standard
degree $F_0(Y)\le0$ plus local corrections $g_p^{\eta_p}(Y)$.
The standard bound follows from the integral exterior coordinates.
At $p$ we have opposite exponents $\pm m_i$, $|m_i|\le D$, in
one common integral local basis since $p$ is odd and split.
For the primitive exterior coordinates $a_J$ of $Y$ in this basis,
\[
 g_p^\pm(Y)=(\log p)\min_J\left(v_p(a_J)\mp\sum_{i\in J}m_i\right),
 \qquad g_p^+(Y)+g_p^-(Y)\le0 .
\]
Indeed the minimum is the exponent removed to make the exterior
vector primitive again. Use an index with unit coordinate for the
inequality. For $Y\subset Y'$ the change of $g_p^+-g_p^-$ is at
most $r_p\dim(Y'/Y)$ in absolute value. Intersect the two local
lattices with $Y'$ and project to $Y'/Y$. They still contain
$p^{2D}$ times each other. Via the intersection the same bound
holds for arbitrary pairs with distance
$d(Y,Y')=\dim(Y+Y')-\dim(Y\cap Y')$.

Take the largest maximizer $Y_\eta(t)$ of $F_\eta(Y)-t\dim Y$.
At each rank discreteness of exterior vectors gives attainment.
The degree of the sum plus that of the intersection is at least
the sum of the degrees, by orthogonal projection and saturation.
Thus the sum of two maximizers is a maximizer. The same comparison
at two parameters makes the largest maximizers decreasing in $t$.
The upper envelope has slopes increasing from $-n$ to zero.
Its breakpoints, counted with the jumps of slope, give the stated
$\lambda_i$. Their sum is zero by the full degree. Isometry makes
these numbers and $R(t)=\dim Y_\eta(t)$ independent of the signs.

Fix the signs away from $p$. Then
\[
 Y_+(t+r_p)\subseteq Y_-(t)\subseteq Y_+(t-r_p).
\]
For the first inclusion compare $A=Y_+(t+r_p)$ with $A\cap B$,
where $B=Y_-(t)$. The gain in $F_+$ is at least $t+r_p$ times
the rank gain. In $F_-$ at least $t$ times that rank gain remains.
The sum and intersection inequality therefore allows adding $A$
to $B$ at no loss. Maximality gives the inclusion. Interchange
signs and shift $t$ for the other one.

The conditional average of the two corrections evaluated at their
own optimizers is at most $r_p d(Y_+(t),Y_-(t))/4$, by the
nonpositive sum and the difference bound above. Both subspaces
lie between the displayed endpoints. Sum over $p$ and average.
Away from the finitely many breakpoints this yields
\[
 \sum_{\lambda_i>t}\lambda_i
 \le\tfrac14\sum_p r_p\{R(t-r_p)-R(t+r_p)\}.
\]
Integrate on the real line, subtracting the zero sum
$\sum_i\lambda_i{\bf1}_{t<0}$ on the left. This gives the second
moment. Multiplying instead by $ae^{at}$ for $a>0$ and integrating
gives $(\log\sum_i e^{a\lambda_i})'\le
\frac12\sum_p r_p\sinh(ar_p)$. Integrate from zero. Reflection
$t\mapsto-t$ gives the same inequality for the opposite slopes.
Finally $\sum(\lambda_i)_+=\frac12\sum|\lambda_i|$, so
Cauchy--Schwarz gives the last assertion.
\end{proof}

After division by $Dn$ the bound is $O_h(\sqrt{X\log X})$ by
Chebyshev's estimate. The divisors here depend on $U$. If we fix
them once using the full set $S$, a cut edge leaves a cost
$Dw_e$ at its surviving end. We next keep these costs.

\section{The minimum cost of a common linear restriction}\label{sec:fourpoint}

Write $\mathcal M_*$ for the balanced lattice for $S$ and take $N=4m$ copies. At a lower vertex keep the $r=N/2$ consecutive
nodes
\[
 J_A=\{j\bmod N:\theta_A-j/N\in[-1/4,1/4)\bmod1\}.
\]
At an upper vertex first subtract $s\in\mathbb R/\mathbb Z$ from
$\theta_A$. Impose the same additional linear equations at every
vertex, with solution space $V\subseteq K^N$. Put
\[
 d_V(I)=\dim_K(V\cap K^I),\qquad
 \mathcal K_V=\mathcal M_*^{\oplus N}\cap
              \bigoplus_A(V\cap K^{J_A}).
\]
Require $d_V(J)=k$ for every semicircle $J$. We measure the cost
by $-\deg\mathcal K_V/(2DNZ)$ in the successive limits above.
Write $\|x\|$ for distance to the nearest integer and
\[
 C(s)=\sum_v w_v\ell_v\|z(v)-s\|.
\]

\begin{main}[Common restrictions]\label{commonwidth}
Every such restriction has limiting cost at least $(k/r)C(s)$,
with a lower limit if the space varies with the table.
For $k=m$, suppose also that $V$ contains no coordinate axis
and that on each $J$ every coordinate of $J$ occurs in some
vector of $V\cap K^J$. Then the sharp lower bound is
\[
 C_*(s)=\sum_v w_v\ell_v F_N(\|z(v)-s\|),\qquad
 F_N(d)=\frac d2+\frac{\min(1,Nd,N(1/2-d))}{2N}.
\]
One fixed system attains it for every $s$. For $0\le i<m$ impose
\[
           x_{2i}+x_{2i+1}+x_{2i+r}+x_{2i+1+r}=0.
\]
\end{main}

\subsection{Why large coefficients cannot evade the bound}
\begin{proof}
We first prove the finite inequality
\begin{equation}\label{commonlower}
 -\deg\mathcal K_V\ \ge\
 2D\sum_{e=(A,A')}w_e\{k-d_V(J_A\cap J_{A'})\}.
\end{equation}
For a semicircle $J$ take the saturated module
$L_J=V\cap K^J\cap\oa^N$ and let $H_J$ be its log covolume.
It has an integral basis over the principal ideal domain $\oa$.
For every nonzero maximal minor $\Delta$ of the basis matrix
$\log|\NN_{K/\QQ}\Delta|\le H_J$ by orthogonal projection to
the selected coordinates. In particular $H_J\ge0$.

Write $b=2D$. Let $I_e$ be the length of the intersection of
the two images of $L_J,L_{J'}$ modulo $v^b$, with $J,J'$ the
endpoint cuts. Each image has length $bk$ by saturation.
The congruence costs $2bk-I_e$ locally, and the two denominators
return $bk$. Thus
\[
 -\deg\mathcal K_V=\sum_A H_{J_A}+\sum_e w_e(bk-I_e).
\]
On the $J$ side the intersection must vanish on $J\setminus J'$,
a prefix or suffix of $J$. The projection onto these rows has
rank $q=k-d_V(J\cap J')$. Its nonzero Smith factors have valuations
$\lambda_1,\ldots,\lambda_q$. The kernel modulo $v^b$ gives
\[
 I_e-bd_V(J\cap J')\le\sum_{i=1}^q\min(b,\lambda_i)
                              \le v(\Delta_J^\pm).
\]
For $\Delta_J^\pm$ scan rows from the corresponding end, retaining
each row independent of its predecessors until $k$ are retained.
The first $q$ come from the difference. Expand the determinant
along them. Each resulting minor of order $q$ is divisible by
the product of the Smith factors. Empty determinants are one.
Thus only two fixed minors at a vertex pay for every incident
edge. Average the bounds at the two endpoints. At each vertex
each place occurs at most once, so the total correction there
is at most $\frac12\sum_\pm\log|\NN_{K/\QQ}\Delta_J^\pm|\le H_J$.
This proves \eqref{commonlower}. For fixed $V$ it is exact up to
$\sum_A H_{J_A}$ since the saturated common module already gives
intersection length at least $bd_V(J\cap J')$.

Let $f(j)$ be the average of $d_V$ on cyclic intervals of $j$
nodes, $0\le j\le r$. The sum of two supported spaces is contained
in the space on the union, and their intersection is the space on
the intersection. Applying this to adjacent translates gives
$2f(j)\le f(j-1)+f(j+1)$. As $f(0)=0$ and $f(r)=k$, the mean
loss for a displacement of $t$ nodes has the form
\[
 k-f(r-t)=kt/r+g(t),\qquad g(0)=g(r)=0,\qquad g\text{ concave}.
\]
Use linear interpolation. At an edge of angular displacement
$d=\|z(v)-s\|$, uniform translation gives the two integers
bracketing $Nd$, with mean $Nd$ and uniform cyclic starting
node conditional on either count. Thus the normalized loss
is $(k/r)d+g(Nd)/N$. For fixed $N$ there are only finitely
many integer dimension tables, so the lower bound passes to
varying spaces as well. The full space gives $C(s)$.

Now $k=r/2$. No axis gives $f(1)=0$, and using every coordinate
gives $f(r-1)=k-1$ by deleting the first node of a semicircle.
Thus $g(1)=g(r-1)=1/2$. Concavity forces $g(t)\ge1/2$ at every
interior integer. This proves the sharper bound, including $r=2$.

For attainment each group of four nodes contains two antipodal
pairs. A semicircle selects one node from each pair, leaving a
single difference vector in that group. It survives at both ends
exactly when neither pair switches. The $t$ switching pairs form
a cyclic interval among $r$ pairs. For $0<t<r$ the expected number
of groups touched is $(t+1)/2$, by the two possible parities of
its first pair. For $t=0,r$ the counts are $0,m$. These values
attain the bound at every integer, hence after interpolation.
\end{proof}

\subsection{The part that still depends on primes}
The calculation separates a loss of rank from an arithmetic
saving. If the selected nodes in a group change, the two difference
vectors have a unit minor of order two. Each end then pays $D$
layers. If both pairs switch, the group still pays only once.
Writing $B_e$ for the number of groups touched gives exactly
\[
 -\deg\mathcal K_V=2D\sum_e w_e B_e+m|S|\log2 .
\]
The last term comes from length $\sqrt2$ in both real dimensions.
Equivalently, the sum of the four coordinates maps onto the
entire paired lattice when a common node remains. If none remains,
its image has both entries divisible by $\pi_v^D$ in balanced
coordinates, losing length $2D$ inside the paired lattice.

For comparison take evaluations at $0,\ldots,N-1$ of polynomials
of degree less than $3N/4$. Vanishing outside an interval of $j$
nodes leaves dimension $(j-N/4)_+$ by interpolation. The cost
per edge is $\min(d,1/4)$ after normalization. Its mean is $3/16$.
For the four-point restriction, direct integration gives
\[
 \int_0^1 C_*(s)\dd s
    =\left(\frac18+\frac1{2N}-\frac1{N^2}\right)W,\qquad
 \int_0^1 C_*(s)e^{2\pi i s}\dd s
    =-\frac1{2\pi^2}\sum_v w_v\ell_v\xi(v).
\]
Indeed the correction to $d/2$ is periodic with period $1/2$
as a function on the circle. The polynomial restriction has the
same first coefficient, by integrating $\min(d,1/4)$.
For $N\asymp\sqrt X$ we have $0\le C_*-C/2\le W/(2N)=O_h(\sqrt X)$.

\paragraph{Realizing the copies by ideal multiplication.}
One can obtain the same limits on a single set of labels.
Take $\mathfrak q=(7+3\sqrt2)$ of norm $31$, outside the band.
Its angle is irrational by the valuation argument above.
Use the translates $A\mathfrak q^{n_j}$ with $n_0=0$ and
strictly increasing exponents, approximating $-j/N$ from the
right by $n_j z(\mathfrak q)$ modulo one for $j>0$.
For fixed $s$ and a finite table the half-open convention then
gives precisely the indicated cuts on the translated angles.
The exponents are chosen before increasing $D$ because $B$ has
been canceled in $\theta_A$. By unique factorization and
Theorem~\ref{C} the only new conditions are along each chain
at $\mathfrak q$. Their total log index is
$|S|\log31\sum_{j=0}^{N-2}(1+n_j)$, still an upper bound after
restriction. This disappears upon division by $D$. No uniform
effective choice of depth in $X$ is implicit.

\subsection{Does optimizing over sublattices change the answer?}

Let $l_A$ be the sum of incident weights at $A$, and $l$ their
vertex average. For the full space and the four-point restriction
respectively write $\Phi_{\rm full},\Phi_*$ for the quantity
\[
 \Phi_V(u)=\frac{\max_{Y\subseteq\mathcal K_V}
                \{\deg Y+(Dlu/2)\,\mathrm{rank}\,Y\}}{DlN|S|}.
\]
For $N\asymp\sqrt X$ the following estimates hold for both upper
and lower limits in $D,H,M$, uniformly in $s$.
\[
 \Phi_{\rm full}(3/4)=3/8-C(s)/W+O_h(\sqrt{\log X/X}),\qquad
 \Phi_*(1)=1/4-C_*(s)/W+O_h(\sqrt{\log X/X}).
\]

To see this, use the individual coordinates or the difference
vectors above as directions $i$ at $A$. Let $b_{Ai}$ sum the
weights of edges on which that direction loses its partner.
Temporarily divide by a generator of the product of $v^D$ over
these edges. At each place the surviving pairs have opposite
exponents as in Theorem~\ref{spread}. Unpaired directions become
standard. The same vertex signs work for all directions at once,
so the proof of that theorem applies in coefficient coordinates.
Restoring each generator multiplies lengths in its two real
dimensions by singular values with logarithms
$Db_{Ai}/2+O(1)$. Indeed a unit balances the two embeddings
to within a fixed factor, and a difference vector has length
$\sqrt2$ in copy space. We choose these generators balanced.
By taking zero or the whole lattice for a lower bound, and using
the product of the smallest singular values at each rank for
an upper bound, we obtain, with $a_{Ai}=u-b_{Ai}/l$,
\[
 \frac{(\sum_{A,i}a_{Ai})_+}{N|S|}-O(1/(Dl))
 \le\Phi_V(u)\le
 \frac{\sum_{A,i}(a_{Ai})_+}{N|S|}
 +O\left(\frac{\sqrt{\sum_p\log^2p}}{l}+\frac1{Dl}\right).
\]

Away from the exponent box faces, the incident primes have norms
in an interval $(Y,e^hY)$ with $e^{-h}X\le Y\le X$.
The prime ideal theorem for each fixed $\xi^j$, $j\ne0$,
gives uniform angular distribution with weights $\log p$
\cite[Chapter~5]{IK}. These characters have infinite order and
are trivial on rational ideals. To get uniformity over arcs and
norm endpoints, approximate the rectangles from inside and outside
on a fixed finite grid, then refine it. Prime powers and inert
primes contribute $o(X)$. Thus $l\asymp_h X$ and
$l_A/l\le e^h+o_h(1)$ off the faces. For a single node the
partner is retained on an arc of length $1/2$. For an adjacent
selected pair the arc has length $1/2-1/N$. At most one group
per vertex is not adjacent. Hence $a_{Ai}>0$ for the two indicated
tests for large $X$, except for that group and the vanishing
fraction of faces. Here we use $e^h<4/3$.
The exceptional group costs $O_h(1/N)$. We can now sum the
actual $b_{Ai}$, without asking for a rate in equidistribution.
Each lost direction contributes at both ends and
$l|S|/(2Z)\to W$. This proves the estimates.

The mean terms agree in the limit. Their difference is
$1/8-C(s)/(2W)+O_h(\sqrt{\log X/X})$. Thus the fluctuation
of the full cost remains even after optimizing over sublattices.

\paragraph{The missing estimate.}
If $C_*(s)\ge W/8-O_{h,\epsilon}(X^{1/2+\epsilon})$ uniformly in
$s$, subtract this lower bound before taking the first Fourier
coefficient. The remaining nonnegative function has integral
$O_{h,\epsilon}(X^{1/2+\epsilon})$, which bounds that coefficient
as well. Theorem~\ref{spread} controls lattices after separate
balancing. It gives no such estimate for the change in centers
under a common normalization. The calculation here concerns the
first character. The four degrees in Theorem~\ref{four} still
require control of the indicated family of powers.

\paragraph{Acknowledgement.}
OpenAI Codex (GPT-6) was used extensively for mathematical exploration, drafting and computational checks. The analytic and representation-theoretic inputs are cited where used.

\small\linespread{0.98}\selectfont

\end{document}